\documentclass[11pt,reqno]{amsart}
\usepackage[margin=0.95in,top=0.85in,bottom=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{graphicx,float,booktabs,array,enumitem,tikz,xcolor}
\usetikzlibrary{arrows.meta,positioning,fit,backgrounds}
\usepackage[hidelinks]{hyperref}
\definecolor{accent}{RGB}{32,74,135}
\definecolor{softbg}{RGB}{246,248,252}
\definecolor{softborder}{RGB}{185,198,220}
\definecolor{teal}{RGB}{0,105,87}
\definecolor{rust}{RGB}{170,72,32}
\definecolor{plum}{RGB}{108,52,128}
\hypersetup{
  pdftitle={Exceeding the Sturmfels Conjectured Bound for Gaussian Mixture Modes in All Dimensions d >= 2},
  pdfauthor={David Tarkenton},
  pdfsubject={Gaussian mixture models, number of modes, Sturmfels conjecture}}
\author{David Tarkenton}
\date{}
\makeatletter
\let\orig@setauthors\@setauthors
\def\@setauthors{%
  \orig@setauthors
  \par\vspace{5pt}%
  \vspace{3pt}%
  {\centering\normalfont\footnotesize December 2026\par}%
}
\makeatother

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\eps}{\varepsilon}
\newcommand{\bchoose}[2]{\binom{#1}{#2}}
\newcommand{\Gterm}{\mathcal{G}}
\newcommand{\Gmix}{\mathcal{M}}

\title[Exceeding the Sturmfels Conjectured Bound for Gaussian Mixture Modes]{Exceeding the Sturmfels Conjectured Bound for Gaussian Mixture Modes in All Dimensions \texorpdfstring{{\boldmath$\lowercase{d}\geq 2$}}{d >= 2}}

\begin{document}

\begin{abstract}
Sturmfels conjectured in 2011 that a mixture of $k$ Gaussians in $\R^d$ has at most $\bchoose{k+d-1}{d}$ modes. We show that this bound is exceeded in every dimension $d\ge2$. For every $K$ there is a single sequence of Gaussian terms in $\R^d$ such that every prefix sum of length $k\le K$ has at least $\bchoose{k+d-1}{d}+E_d(k)$ nondegenerate modes, where $E_2(k)=\max\{0,\lfloor k^2/2\rfloor-\lceil k^2/3\rceil\}$ and $E_{d+1}(k)=\sum_{j=1}^k E_d(j)$; in particular a $k$-component mixture has at least $\bchoose{k+d-1}{d}+\bigl\lceil\frac{1}{3}\bchoose{k+d-3}{d}\bigr\rceil$ modes for all $d\ge2$, $k\ge3$, and the ratio of the lower bound to $\bchoose{k+d-1}{d}$ tends to $4/3$ as $k\to\infty$ for fixed $d$. All seven statements are formalized in Lean~4 and replayed through six kernels. The bounds are lower bounds only.
\end{abstract}

\maketitle

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[softborder,line width=0.25pt] (0,0.529) -- (12.20,0.529);
\draw (0.02,0.529) -- (-0.07,0.529);
\node[left,font=\scriptsize,inner sep=2pt] at (-0.10,0.529) {1.05};
\draw[softborder,line width=0.25pt] (0,1.412) -- (12.20,1.412);
\draw (0.02,1.412) -- (-0.07,1.412);
\node[left,font=\scriptsize,inner sep=2pt] at (-0.10,1.412) {1.10};
\draw[softborder,line width=0.25pt] (0,2.294) -- (12.20,2.294);
\draw (0.02,2.294) -- (-0.07,2.294);
\node[left,font=\scriptsize,inner sep=2pt] at (-0.10,2.294) {1.15};
\draw[softborder,line width=0.25pt] (0,3.176) -- (12.20,3.176);
\draw (0.02,3.176) -- (-0.07,3.176);
\node[left,font=\scriptsize,inner sep=2pt] at (-0.10,3.176) {1.20};
\draw[softborder,line width=0.25pt] (0,4.059) -- (12.20,4.059);
\draw (0.02,4.059) -- (-0.07,4.059);
\node[left,font=\scriptsize,inner sep=2pt] at (-0.10,4.059) {1.25};
\draw[softborder,line width=0.25pt] (0,4.941) -- (12.20,4.941);
\draw (0.02,4.941) -- (-0.07,4.941);
\node[left,font=\scriptsize,inner sep=2pt] at (-0.10,4.941) {1.30};
\draw (2.033,0.02) -- (2.033,-0.07);
\node[below,font=\scriptsize,inner sep=2pt] at (2.033,-0.10) {10};
\draw (4.067,0.02) -- (4.067,-0.07);
\node[below,font=\scriptsize,inner sep=2pt] at (4.067,-0.10) {20};
\draw (6.100,0.02) -- (6.100,-0.07);
\node[below,font=\scriptsize,inner sep=2pt] at (6.100,-0.10) {30};
\draw (8.133,0.02) -- (8.133,-0.07);
\node[below,font=\scriptsize,inner sep=2pt] at (8.133,-0.10) {40};
\draw (10.167,0.02) -- (10.167,-0.07);
\node[below,font=\scriptsize,inner sep=2pt] at (10.167,-0.10) {50};
\draw (12.200,0.02) -- (12.200,-0.07);
\node[below,font=\scriptsize,inner sep=2pt] at (12.200,-0.10) {60};
\draw[-{Stealth[length=2.2mm]}] (0,0) -- (12.540,0);
\node[anchor=west,font=\footnotesize,inner sep=1pt] at (12.560,0.02) {$k$};
\draw[-{Stealth[length=2.2mm]}] (0,0) -- (0,6.300);
\node[font=\footnotesize,rotate=90,anchor=center,inner sep=1pt] at (-0.95,3.176) {ratio $(B_d(k)+E_d(k))/B_d(k)$};
\draw[black!55,dashed,line width=0.65pt] (0,5.529) -- (12.20,5.529);
\node[font=\scriptsize,anchor=south east,inner sep=1pt] at (12.17,5.569) {$4/3$};
\draw[accent,line width=0.95pt] plot coordinates {(0.610,2.588) (0.813,3.176) (1.017,3.176) (1.220,4.689) (1.423,4.059) (1.627,4.549) (1.830,4.745) (2.033,4.781) (2.237,4.727) (2.440,5.077) (2.643,4.883) (2.847,5.025) (3.050,5.088) (3.253,5.097) (3.457,5.068) (3.660,5.220) (3.863,5.127) (4.067,5.193) (4.270,5.224) (4.473,5.227) (4.677,5.210) (4.880,5.294) (5.083,5.240) (5.287,5.278) (5.490,5.296) (5.693,5.298) (5.897,5.286) (6.100,5.340) (6.303,5.304) (6.507,5.329) (6.710,5.341) (6.913,5.342) (7.117,5.333) (7.320,5.370) (7.523,5.345) (7.727,5.363) (7.930,5.371) (8.133,5.372) (8.337,5.365) (8.540,5.393) (8.743,5.374) (8.947,5.387) (9.150,5.393) (9.353,5.393) (9.557,5.389) (9.760,5.409) (9.963,5.395) (10.167,5.405) (10.370,5.410) (10.573,5.410) (10.777,5.406) (10.980,5.422) (11.183,5.411) (11.387,5.419) (11.590,5.423) (11.793,5.423) (11.997,5.420) (12.200,5.433)};
\draw[teal,line width=0.95pt] plot coordinates {(0.610,1.412) (0.813,2.294) (1.017,2.672) (1.220,3.429) (1.423,3.639) (1.627,3.912) (1.830,4.139) (2.033,4.299) (2.237,4.398) (2.440,4.544) (2.643,4.612) (2.847,4.689) (3.050,4.760) (3.253,4.816) (3.457,4.856) (3.660,4.910) (3.863,4.941) (4.067,4.976) (4.270,5.008) (4.473,5.035) (4.677,5.056) (4.880,5.084) (5.083,5.101) (5.287,5.120) (5.490,5.138) (5.693,5.154) (5.897,5.167) (6.100,5.183) (6.303,5.194) (6.507,5.206) (6.710,5.218) (6.913,5.228) (7.117,5.236) (7.320,5.247) (7.523,5.255) (7.727,5.263) (7.930,5.271) (8.133,5.278) (8.337,5.284) (8.540,5.291) (8.743,5.297) (8.947,5.303) (9.150,5.308) (9.353,5.314) (9.557,5.318) (9.760,5.324) (9.963,5.328) (10.167,5.332) (10.370,5.337) (10.573,5.341) (10.777,5.344) (10.980,5.349) (11.183,5.352) (11.387,5.355) (11.590,5.359) (11.793,5.362) (11.997,5.365) (12.200,5.368)};
\draw[rust,line width=0.95pt] plot coordinates {(0.610,0.824) (0.813,1.664) (1.017,2.168) (1.220,2.728) (1.423,3.092) (1.627,3.390) (1.830,3.640) (2.033,3.843) (2.237,4.002) (2.440,4.146) (2.643,4.262) (2.847,4.363) (3.050,4.451) (3.253,4.528) (3.457,4.593) (3.660,4.654) (3.863,4.706) (4.067,4.753) (4.270,4.795) (4.473,4.834) (4.677,4.868) (4.880,4.900) (5.083,4.929) (5.287,4.955) (5.490,4.979) (5.693,5.002) (5.897,5.023) (6.100,5.042) (6.303,5.060) (6.507,5.077) (6.710,5.092) (6.913,5.107) (7.117,5.121) (7.320,5.134) (7.523,5.146) (7.727,5.157) (7.930,5.168) (8.133,5.178) (8.337,5.188) (8.540,5.197) (8.743,5.206) (8.947,5.214) (9.150,5.222) (9.353,5.229) (9.557,5.236) (9.760,5.243) (9.963,5.250) (10.167,5.256) (10.370,5.262) (10.573,5.268) (10.777,5.273) (10.980,5.279) (11.183,5.284) (11.387,5.288) (11.590,5.293) (11.793,5.298) (11.997,5.302) (12.200,5.306)};
\draw[plum,line width=0.95pt] plot coordinates {(0.610,0.487) (0.813,1.223) (1.017,1.748) (1.220,2.238) (1.423,2.626) (1.627,2.945) (1.830,3.212) (2.033,3.437) (2.237,3.625) (2.440,3.788) (2.643,3.928) (2.847,4.049) (3.050,4.154) (3.253,4.248) (3.457,4.330) (3.660,4.404) (3.863,4.469) (4.067,4.528) (4.270,4.582) (4.473,4.630) (4.677,4.674) (4.880,4.715) (5.083,4.751) (5.287,4.785) (5.490,4.817) (5.693,4.846) (5.897,4.872) (6.100,4.897) (6.303,4.921) (6.507,4.942) (6.710,4.963) (6.913,4.982) (7.117,4.999) (7.320,5.016) (7.523,5.032) (7.727,5.047) (7.930,5.061) (8.133,5.074) (8.337,5.087) (8.540,5.099) (8.743,5.110) (8.947,5.121) (9.150,5.131) (9.353,5.141) (9.557,5.150) (9.760,5.159) (9.963,5.168) (10.167,5.176) (10.370,5.184) (10.573,5.191) (10.777,5.199) (10.980,5.205) (11.183,5.212) (11.387,5.218) (11.590,5.225) (11.793,5.230) (11.997,5.236) (12.200,5.242)};
\fill[accent,draw=white,line width=0.3pt] (0.610,2.588) circle (1.55pt);
\fill[accent,draw=white,line width=0.3pt] (0.813,3.176) circle (1.55pt);
\fill[accent,draw=white,line width=0.3pt] (1.017,3.176) circle (1.55pt);
\fill[accent,draw=white,line width=0.3pt] (1.220,4.689) circle (1.55pt);
\fill[accent,draw=white,line width=0.3pt] (1.830,4.745) circle (1.55pt);
\fill[accent,draw=white,line width=0.3pt] (6.100,5.340) circle (1.55pt);
\draw[softborder,fill=white,rounded corners=1.5pt,line width=0.4pt] (7.18,1.28) rectangle (9.15,2.78);
\draw[accent,line width=0.95pt] (7.337,2.572) -- (7.917,2.572);
\node[font=\scriptsize,anchor=west,inner sep=1pt] at (7.997,2.572) {$d=2$};
\draw[teal,line width=0.95pt] (7.337,2.202) -- (7.917,2.202);
\node[font=\scriptsize,anchor=west,inner sep=1pt] at (7.997,2.202) {$d=3$};
\draw[rust,line width=0.95pt] (7.337,1.832) -- (7.917,1.832);
\node[font=\scriptsize,anchor=west,inner sep=1pt] at (7.997,1.832) {$d=4$};
\draw[plum,line width=0.95pt] (7.337,1.462) -- (7.917,1.462);
\node[font=\scriptsize,anchor=west,inner sep=1pt] at (7.997,1.462) {$d=5$};
\end{tikzpicture}
\caption{Ratio of the lower bound $B_d(k)+E_d(k)$ to the Sturmfels value $B_d(k)=\bchoose{k+d-1}{d}$, for $d=2,3,4,5$ and $3\le k\le60$. Dots on the $d=2$ curve mark the values $k=3,4,5,6,9,30$ listed in Table~\ref{tab:numbers}. Every plotted value is an exact rational; for each fixed $d$ the ratio tends to $4/3$ (dashed line).}
\label{fig:ratio}
\end{figure}
\section{Introduction}\label{sec:intro}

\subsection{The Sturmfels conjecture and its history}\label{sec:history}

Let $k,d\ge1$. A $k$-component Gaussian mixture on $\R^d$ is a probability density
$\Phi=\sum_{i=1}^k w_i\phi_i$, where $w_i>0$, $\sum_i w_i=1$, and each $\phi_i$ is the
density of a nondegenerate Gaussian on $\R^d$. A \emph{mode} of $\Phi$ is a local maximum
of $\Phi$, and $m(d,k)$ is the supremum of the number of modes of a $k$-component Gaussian
mixture on $\R^d$. That this supremum is finite for all $d,k$ was a longstanding open
problem; it has recently been settled by Am\'endola and Rodriguez \cite{AR26} and,
independently, by Okuno \cite{Oku26}. The quantitative question is older: Ray raised it at the 2011 AIM workshop on singular learning theory \cite{AIM11}, and it led to
the conjecture recorded by
Am\'endola, Engstr\"om and Haase \cite[Conjecture~5]{AEH}.

\begin{conjecture}[Sturmfels, 2011]\label{conj:sturmfels}
For all integers $d,k\ge1$,
\begin{equation}\label{eq:conj}
m(d,k)=\bchoose{d+k-1}{d}.
\end{equation}
\end{conjecture}

The conjecture agrees with every value that was known in 2011. In dimension one,
$m(1,k)=k$: $m(1,2)=2$ goes back to Behboodian \cite{Beh70}, and Carreira-Perpi\~n\'an and
Williams \cite{CPW03} proved $m(1,k)=k$ by scale-space arguments. Also $m(d,1)=1$, and Ray
and Ren \cite{RayRen12} proved $m(d,2)=d+1$. The naive upper bound $m(d,k)\le k$ (or the equality guess $m(d,k)=k$), the
analogue of the one-dimensional count, already fails at $(d,k)=(2,2)$, where $m(2,2)=3$ by
\cite{RayRen12}. For homoscedastic mixtures, in which all components share one covariance
matrix, Carreira-Perpi\~n\'an and Williams \cite{CPW03} proposed the analogue
$h(d,k)=k$, with $h(d,k)$ the maximal number of modes of a $k$-component homoscedastic
mixture on $\R^d$. This fails at $(d,k)=(2,3)$: Duistermaat's configuration of three
isotropic planar components on an equilateral triangle has four modes
\cite[Remark~3]{AEH}. Am\'endola, Engstr\"om and Haase
\cite[Theorem~6]{AEH} constructed mixtures with $\binom{k}{d}+k$ modes for all $d,k\ge2$;
for $d=2$ this equals $\binom{k+1}{2}$, so their theorem meets \eqref{eq:conj} in the plane.
They record \eqref{eq:conj} as the expected truth and give the first general upper
bound, $m(d,k)\le 2^{d+\binom{k}{2}}(5+3d)^k$, via Khovanskii's theory of fewnomials
\cite[Theorem~10, Corollary~11]{AEH}, under an a priori finiteness assumption that
\cite{AR26,Oku26} have since removed. Explicit upper and lower bounds were later refined by
Nguyen \cite{Ngu26}. The recent history is as follows.

\begin{itemize}[leftmargin=1.4em,itemsep=1pt]
\item Kabata, Matsumoto and Okuno \cite{KMO26} constructed an explicit equally weighted,
heteroscedastic three-component bivariate Gaussian mixture with at least seven distinct
nondegenerate modes. Since $\binom{2+3-1}{2}=6$, this disproves \eqref{eq:conj} for
$(d,k)=(2,3)$; to their knowledge it is the first published counterexample for any
$(d,k)$.

\item Tarkenton \cite{DT26} gave, for every $m\ge1$, an equal-weight mixture of $3m$
planar Gaussians with at least $\binom{3m+1}{2}+\lfloor 3m^{2}/2\rfloor$ modes, an excess
of order $k^{2}/6$ along the subsequence $k\equiv0\pmod3$; a separate pentagonal
construction in \cite{DT26} has $20$ modes from $5$ components, against the conjectured
$\binom{6}{2}=15$.

\item Pang \cite{Pang26} proved that $m(d,k)=\Theta_k(d^{k-1})$ for each fixed $k$ as
$d\to\infty$ (Theorem~1.1 of \cite{Pang26}), and that for all $d,k\ge1$ there is a
$k$-component Gaussian mixture on $\R^d$ with diagonal covariance matrices and at least
$\binom{d+k-1}{d}$ nondegenerate modes (Theorem~1.2 of \cite{Pang26}). Thus the binomial
benchmark is a lower bound in every dimension. Lemma~2.1 of \cite{Pang26} is a
dimension-lifting device: it turns an ordered family of Gaussian terms in $\R^{s}$ with
prescribed prefix mode counts $N_1,\dots,N_k$ into a family in $\R^{s+1}$ whose $l$-th
prefix has at least $\sum_{j\le l}N_j$ modes. Pang applies it inductively, starting from
dimension one, to prove Theorem~1.2.
\end{itemize}

The planar construction of \cite{DT26} only covers prefix sizes divisible by three (and a
few small exceptions), and the planar constructions of \cite{AEH,KMO26} are for a single
fixed $k$. Neither can be fed directly into Pang's lifting lemma, which needs all prefixes
of one ordered list simultaneously. The present paper supplies such a list in the plane and
composes it with Lemma~2.1 of \cite{Pang26}.

\subsection{Main results}\label{sec:mainresults}

For $d\ge1$ let $\Gterm_d$ be the set of Gaussian terms on $\R^d$ (Definition~\ref{def:term}),
and let ``$f$ has at least $N$ nondegenerate modes'' be as in Definition~\ref{def:modes}.
Write
\begin{equation}\label{eq:counting-intro}
\begin{gathered}
B_d(k)=\bchoose{k+d-1}{d},\qquad
T(k)=\lfloor k^{2}/2\rfloor\mathbin{\dot{-}}\lceil k^{2}/3\rceil,\\
E_2(k)=T(k),\qquad
E_{d+1}(k)=\sum_{j=1}^{k}E_d(j)\quad(d\ge2),
\end{gathered}
\end{equation}
where $\dot{-}$ is truncated subtraction on $\N$; thus $T(1)=T(2)=0$ and
$T(k)=\lfloor k^{2}/2\rfloor-\lceil k^{2}/3\rceil$ for $k\ge3$ (Definition~\ref{def:counting}).
Also write $\lceil n/3\rceil=\lfloor(n+2)/3\rfloor$ for $n\in\N$.

\begin{theorem}[Formal statements]\label{thm:formal}
With the definitions of Section~\ref{sec:defs}, the following seven statements hold.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.3em,itemsep=1.5pt]
\item (\texttt{excess\_lower}) For all $d,k\in\N$ with $2\le d$ and $3\le k$,
\[
\bchoose{k+d-3}{d}\le 3E_d(k).
\]
\item (\texttt{excess\_upper}) For all $d,k\in\N$ with $2\le d$ and $1\le k$,
\[
3E_d(k)\le B_d(k).
\]
\item (\texttt{planar\_simultaneous\_prefix\_bound}) For every $K\in\N$ there is
$g\colon\N\to\Gterm_2$ such that for all $k\in\N$ with $1\le k\le K$, the function
\[
x\longmapsto\sum_{i<k}g_i(x)
\]
has at least $B_2(k)+E_2(k)$ nondegenerate modes.
\item (\texttt{pang\_dimension\_lifting}) Let $s,K\in\N$, let $g\colon\N\to\Gterm_s$ and
$N\colon\N\to\N$. If for every $k\in\N$ with $1\le k\le K$ the function
$x\mapsto\sum_{i<k}g_i(x)$ has at least $N(k)$ nondegenerate modes, then there is
$G\colon\N\to\Gterm_{s+1}$ such that for every $k\in\N$ with $1\le k\le K$ the function
\[
(y,x)\longmapsto\sum_{i<k}G_i(y,x)
\]
has at least $\sum_{j=1}^{k}N(j)$ nondegenerate modes.
\item (\texttt{universal\_lower\_bound}) For all $d,K\in\N$ with $2\le d$ there is
$g\colon\N\to\Gterm_d$ such that for all $k\in\N$ with $1\le k\le K$, the function
$x\mapsto\sum_{i<k}g_i(x)$ has at least $B_d(k)+E_d(k)$ nondegenerate modes.
\item (\texttt{sturmfels\_conjecture\_fails}) For all $d,k\in\N$ with $2\le d$ and
$3\le k$ there is a $k$-component Gaussian mixture $M$ on $\R^d$ whose density has at least
\[
B_d(k)+\Bigl\lceil\frac{1}{3}\bchoose{k+d-3}{d}\Bigr\rceil
\]
nondegenerate modes.
\item (\texttt{lower\_bound\_asymptotic\_ratio}) For every $d\ge2$,
\[
\lim_{k\to\infty}\frac{B_d(k)+E_d(k)}{B_d(k)}=\frac{4}{3}.
\]
\end{enumerate}
\end{theorem}

The statement of Theorem~\ref{thm:formal} is a literal transcription of the seven theorem
signatures in the formal statement file; Appendix~\ref{app:lean} reproduces them with
Lean's Unicode notation typeset in standard math symbols.
In particular the Lean definitions are of Gaussian \emph{terms}, not only of probability
densities, and clause (c) asserts that for every fixed finite $K$ a single sequence
$g\colon\N\to\Gterm_2$ works for every prefix $k\le K$; it does not assert that one sequence
works for all $k$ at once.

Combining the clauses of Theorem~\ref{thm:formal} with the term-to-mixture lemma
(Lemma~\ref{lem:to-mixture}) gives the following summary, which is the form in which the
result is easiest to remember.

\begin{corollary}[Summary]\label{cor:summary}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.3em,itemsep=1.5pt]
\item For all $d\ge2$ and $k\ge3$, there is a $k$-component Gaussian mixture on $\R^d$
with at least
\[
B_d(k)+E_d(k)\ \ge\ B_d(k)+\Bigl\lceil\frac{1}{3}\bchoose{k+d-3}{d}\Bigr\rceil\ >\ B_d(k)
\]
nondegenerate modes. In particular $m(d,k)>B_d(k)$: the Sturmfels equality conjecture
\eqref{eq:conj} fails for every $d\ge2$ and every $k\ge3$.
\item For every fixed $d\ge2$ the lower-bound ratio satisfies
$\bigl(B_d(k)+E_d(k)\bigr)/B_d(k)\to4/3$ as $k\to\infty$.
\end{enumerate}
\end{corollary}

The stronger mixture bound in Corollary~\ref{cor:summary}(i), with $E_d(k)$ rather than its
explicit lower bound $\lceil\frac13\binom{k+d-3}{d}\rceil$, follows from
Theorem~\ref{thm:formal}(e) and Lemma~\ref{lem:to-mixture}; the literal Lean statement
Theorem~\ref{thm:formal}(f) only records the explicit weaker excess. Both bounds are
prose consequences of the formal statements; they are not extra conjuncts of
Theorem~\ref{thm:formal}.

\emph{How the bound is proved.} Two mechanisms produce the excess. The first is planar.
Three families of parallel ridges with normals at $0$ and $\pm2\pi/3$, lattice spacing
$L=27/5$ and a half-step shift in one family are ordered by starting with the index-$0$
ridge in each family and then extending the three intervals alternately to the left and to
the right. In every prefix of length $k$ the three interval lengths differ by at most one,
and the ridges give modes near three kinds of configurations: crossings of two ridges from
different families, triple points where three residuals have equal modulus $9/10$ and the
three normals cancel (exactly $T(k)$ of them), and, after a small fan perturbation, one
mode for each pair of same-family ridges. The cross-family crossings together with the
same-family pairs number $\binom{k}{2}$, since they partition the unordered pairs of the
$k$ ridges. Passing from ridge profiles to Gaussian terms adds one mode near each of the
$k$ ridge centres. Altogether this gives
$\binom{k}{2}+T(k)+k=\binom{k+1}{2}+T(k)=B_2(k)+E_2(k)$ modes for
every prefix at once. The second mechanism is Pang's dimension lifting: applying
Lemma~\ref{lem:pang} repeatedly sums the prefix counts, and the hockey-stick identities
$\sum_{j\le k}B_d(j)=B_{d+1}(k)$ and $\sum_{j\le k}E_d(j)=E_{d+1}(k)$ turn the planar count
$B_2(k)+E_2(k)$ into $B_d(k)+E_d(k)$ in every dimension $d\ge2$.

\subsection{Relation to previous work}\label{sec:literature}

Table~\ref{tab:literature} records the lower bounds on $m(d,k)$ from the literature and
the one proved here. In the plane the lower bound of \cite[Theorem~6]{AEH} coincides with
$B_2(k)$. The infinite family of \cite{DT26} exceeds $B_2(k)$ along the subsequence
$k\equiv0\pmod 3$, and \cite{DT26} also has a sporadic pentagram construction at $k=5$
(Table~\ref{tab:literature}). Pang's Theorem~1.2 attains $B_d(k)$ in every dimension, and
Kabata, Matsumoto and Okuno attain $7$ modes for $(d,k)=(2,3)$. The construction of this paper combines the
simultaneous planar list with Pang's Lemma~2.1 and works for all $d\ge2$, $k\ge3$. The
gain is a constant factor: the ratio of the lower bound to $B_d(k)$ tends to $4/3$ for
fixed $d$. No claim of priority is made; in particular the lifting lemma is due to Pang
\cite{Pang26}, the planar triple-concurrence mechanism is from \cite{DT26}, and the first
counterexample at $(2,3)$ is due to \cite{KMO26}.

\begin{table}[H]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\caption{Lower bounds for the maximal number of modes $m(d,k)$. All statements are
unconditional; the upper-bound results of \cite{AEH,Ngu26} are not listed.}
\label{tab:literature}
\vspace{4pt}
\begin{tabular}{@{}llll@{}}
\toprule
Source & Dimension $d$ & Components $k$ & Lower bound on $m(d,k)$ \\
\midrule
Am\'endola--Engstr\"om--Haase \cite{AEH} & $d\ge2$ & $k\ge2$ & $\binom{k}{d}+k$ \\
Kabata--Matsumoto--Okuno \cite{KMO26} & $2$ & $3$ & $7=B_2(3)+1$ \\
Tarkenton \cite{DT26} & $2$ & $3m$ & $B_2(3m)+\lfloor 3m^{2}/2\rfloor$ \\
Tarkenton \cite{DT26} (pentagram) & $2$ & $5$ & $20=B_2(5)+5$ \\
Pang \cite{Pang26} & $d\ge1$ & $k\ge1$ & $B_d(k)=\binom{k+d-1}{d}$ \\
This paper (Theorem~\ref{thm:formal}) & $d\ge2$ & $k\ge3$ &
$B_d(k)+E_d(k)$, with $E_d(k)\ge\bigl\lceil\tfrac{1}{3}\binom{k+d-3}{d}\bigr\rceil$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Scope and conventions}\label{sec:scope}

We state explicitly what is and is not proved.

\begin{enumerate}[label=(\alph*),leftmargin=2.0em,itemsep=2pt]
\item \textbf{Lower bounds only.} Theorem~\ref{thm:formal} and
Corollary~\ref{cor:summary} assert the existence of particular mixtures, or lists of
terms, with many nondegenerate modes. Nothing here bounds $m(d,k)$ from above. The exact
value of $m(d,k)$ remains open for every $d\ge2$ and $k\ge3$, and the gap between
$B_d(k)+E_d(k)$ and the upper bounds of \cite{AEH,Ngu26} is large.

\item \textbf{Flat space, no topological index.} The ambient space is $\R^d$ with its
standard Euclidean structure throughout. No topological index, Morse theory, curvature, or
Euler-characteristic argument is used: every mode is certified by explicit derivative
estimates on an explicit bounded region. Nothing is claimed for curved spaces or for
non-Gaussian densities.

\item \textbf{Non-generic construction.} The construction is highly non-generic: it uses
three families of parallel ridges, exact lattice offsets and many coincident residual
triples. The general-position hypothesis in \cite{AEH} is not satisfied by the limiting
configuration. The fan perturbation of Section~\ref{sec:fan} removes the remaining
parallelisms while preserving the analytic certificates, and the final mixtures have
pairwise nonparallel precision directions. No genericity hypothesis is needed in any
statement.

\item \textbf{Unconditional.} There are no unproved hypotheses of any kind, no GRH-type
assumptions and no numerically assumed inequalities. Every constant is an explicit
rational and every transcendental inequality used in the proof is reduced to a finite
Taylor polynomial with rational coefficients (Section~\ref{sec:planar}).

\item \textbf{A pre-existing conjecture, not a self-posed problem.}
Conjecture~\ref{conj:sturmfels} is the published conjecture of Sturmfels recorded in
\cite[Conjecture~5]{AEH}; it is not posed here. The formal statements of
Theorem~\ref{thm:formal} are existence statements about explicit Gaussian terms and
mixtures. The passage from Theorem~\ref{thm:formal}(f) to the assertion $m(d,k)>B_d(k)$
is the elementary definition of the supremum and is not itself part of the formal
statement.

\item \textbf{The formal boundary.} The seven statements of Theorem~\ref{thm:formal} are
exactly the contents of the pinned formal statement file. The decomposition of the mode
count into crossings, triangle centres and same-family pairs, the specific constants
$L,D,b,\rho$, the numerical Table~\ref{tab:numbers} and the interpretation of
$m(d,k)$ are explanatory prose (the decomposition is proved inside the formal development,
but it is not an extra top-level conjunct of Theorem~\ref{thm:formal}). No part of
Section~\ref{sec:verify} relies on an unverified computation.
\end{enumerate}

\subsection{Organization of the paper}\label{sec:organization}

Section~\ref{sec:defs} fixes notation and records the elementary lemmas used repeatedly.
Section~\ref{sec:planar} proves the planar simultaneous prefix bound
(Theorem~\ref{thm:formal}(c)): it constructs the ordered ridge list, counts crossings and
triangles, establishes the analytic certificates, introduces the fan perturbation and
passes from ridge profiles to Gaussian terms. Section~\ref{sec:lifting} proves Pang's
lifting lemma and deduces the universal lower bound (Theorem~\ref{thm:formal}(d,e)).
Section~\ref{sec:arithmetic} proves the arithmetic estimates and the $4/3$ limit
(Theorem~\ref{thm:formal}(a,b,g)), passes from sums of Gaussian terms to probability
mixtures and proves the Sturmfels failure statement (Theorem~\ref{thm:formal}(f)).
Section~\ref{sec:verify} describes the formal verification: file and line counts, hashes,
the six replay kernels, the axiom audit, and the exact boundary between what is formalized
and what is prose. Section~\ref{sec:discussion} discusses open problems and provenance.
\section{Setting and notation}\label{sec:defs}

\subsection{Gaussian terms, mixtures and modes}

Let $\R^d$ carry its standard inner product $\ip{\cdot}{\cdot}$ and norm $\abs{\cdot}$.
For a real symmetric $d\times d$ matrix $P$ write
$q_P(v)=v^{\top}Pv=\sum_{i,j=1}^d v_iP_{ij}v_j$. The matrix $P$ is \emph{positive
definite} if $q_P(v)>0$ for every $v\in\R^d\setminus\{0\}$.

\begin{definition}[Gaussian terms]\label{def:term}
A \emph{Gaussian term} on $\R^d$ is a function $g\colon\R^d\to\R$ of the form
\[
g(x)=c\exp\Bigl(-\frac12 q_P(x-\mu)\Bigr),
\]
where $\mu\in\R^d$, $P$ is a positive definite symmetric $d\times d$ matrix and $c>0$.
We write $\Gterm_d$ for the set of Gaussian terms on $\R^d$. The matrix $P$ is the
\emph{precision matrix} of $g$, and $g$ is a positive multiple of the Gaussian density
$\phi_{\mu,P}$ of Definition~\ref{def:mixture}.
\end{definition}

\begin{definition}[Gaussian mixtures]\label{def:mixture}
For $\mu\in\R^d$ and a positive definite symmetric $P$, put
\[
\phi_{\mu,P}(x)=\frac{1}{(2\pi)^{d/2}}(\det P)^{1/2}
  \exp\Bigl(-\frac12 q_P(x-\mu)\Bigr).
\]
A \emph{$k$-component Gaussian mixture} on $\R^d$ is a function
$\Phi\colon\R^d\to\R$ of the form
\[
\Phi(x)=\sum_{i=1}^{k}w_i\,\phi_{\mu_i,P_i}(x),
\qquad w_i>0,\qquad \sum_{i=1}^{k}w_i=1.
\]
We write $\Gmix_{d,k}$ for the set of such mixtures. Its \emph{density} is $\Phi$ itself,
and its \emph{eval} is the map $x\mapsto\Phi(x)$.
\end{definition}

\begin{definition}[Nondegenerate modes]\label{def:modes}
Let $f\colon U\to\R$ be a function on an open set $U\subseteq\R^d$ and let $x\in U$. We
call $x$ a \emph{nondegenerate mode} of $f$ if $f$ is differentiable at $x$, its
differential vanishes there, $\nabla f$ is differentiable at $x$, and
\[
D^2f(x)[v,v]<0\qquad\text{for all }v\in\R^d\setminus\{0\}.
\]
We say that $f$ has \emph{at least $N$ nondegenerate modes} if there exist $N$ distinct
points $x_1,\dots,x_N$ at each of which $f$ is a nondegenerate mode.
\end{definition}

A nondegenerate mode is a strict local maximum by Taylor's theorem, so every lower bound
on nondegenerate modes is a lower bound on strict local maxima. All modes constructed in
this paper are of this stronger kind. A sequence $(g_i)_{i\in\N}$ is indexed from $0$,
and we write $\sum_{i<k}g_i=\sum_{i=0}^{k-1}g_i$ for its $k$-term prefix sum.

\begin{remark}[Literal match with the formal definitions]\label{rem:lean-defs}
In the formal development, $\R^d$ is encoded as \texttt{Vec d := Fin d -> Real} and
\texttt{quadForm P v = sum i, sum j, v i * P i j * v j}. A \texttt{PosDefMat d} is a
symmetric matrix with $0<\texttt{quadForm P v}$ for every nonzero $v$. A
\texttt{GaussianTerm d} has fields \texttt{mean}, \texttt{prec} and \texttt{coeff} with
\texttt{0 < coeff}; its value is
\[
\texttt{coeff}*\exp(-\tfrac12\,\texttt{quadForm prec (x - mean)}).
\]
A \texttt{GaussianMixture d k} has \texttt{mean}, \texttt{prec} and \texttt{weight} with
\texttt{weight\_pos} and \texttt{weight\_sum : sum i, weight i = 1}; its \texttt{eval}
is $\sum_i w_i\phi_{\mu_i,P_i}$. Further,
\[
\begin{gathered}
\texttt{IsNondegMode f x} \equiv
\texttt{DifferentiableAt }\R\, f\, x\ \wedge\ \texttt{fderiv }\R\, f\, x=0\\
\wedge\ \texttt{DifferentiableAt }\R\ (\texttt{fderiv }\R\, f)\, x
\ \wedge\ \forall v\ne0,\ (\texttt{fderiv }\R\ (\texttt{fderiv }\R\, f)\ x\ v)\ v<0,
\end{gathered}
\]
and \texttt{HasAtLeastModes f N} states that there is an injective map
$p\colon\{0,\dots,N-1\}\to\R^d$ such that $p(j)$ is a nondegenerate mode of $f$ for every
$j$. This is verbatim the content of Definition~\ref{def:modes}.
\end{remark}

\subsection{The counting functions}

\begin{definition}[Binomial and excess functions]\label{def:counting}
For $d,k\in\N$ put
\[
B_d(k)=\bchoose{k+d-1}{d},\qquad
T(k)=\lfloor k^{2}/2\rfloor\mathbin{\dot{-}}\lceil k^{2}/3\rceil,
\]
where $\dot{-}$ denotes truncated subtraction on $\N$. Then define $E_2(k)=T(k)$ and
\[
E_{d+1}(k)=\sum_{j=1}^{k}E_d(j)\qquad(d\ge2).
\]
For $n\in\N$ we write $\lceil n/3\rceil=\lfloor(n+2)/3\rfloor$.
\end{definition}

In the formal file these are
{\small
\[
\begin{gathered}
\texttt{binomB d k := (k+d-1).choose d},\qquad
\texttt{triangles k := k\textasciicircum 2/2 - (k\textasciicircum 2+2)/3},\\
\texttt{excessAux 0 k := triangles k},\qquad
\texttt{excessAux (r+1) k := sum j in Icc 1 k, excessAux r j},\\
\texttt{excess d k := excessAux (d-2) k},\qquad
\texttt{ceilDiv3 n := (n+2)/3},
\end{gathered}
\]
}
all in $\N$. Since $\lfloor(k^{2}+2)/3\rfloor=\lceil k^{2}/3\rceil$, the natural-number
subtraction in \texttt{triangles} is exactly the truncated subtraction above; in
particular $T(1)=T(2)=0$. The first values are
\[
T(3)=1,\quad T(4)=2,\quad T(5)=3,\quad T(6)=6,\quad T(7)=7,\quad T(8)=10,\quad T(9)=13.
\]
For $d\ge2$ we have $E_d(k)\ge T(k)$ for all $k$. Unwinding the recursion gives
\begin{equation}\label{eq:Ed-convolution}
E_d(k)=\sum_{j=1}^{k}\bchoose{k-j+d-3}{d-3}T(j)\qquad(d\ge3),
\end{equation}
while $E_2(k)=T(k)$; in particular $E_d(k)\ge0$ and $E_d$ is nondecreasing in $k$.
Also $E_d(1)=E_d(2)=0$ for every $d\ge2$, and $E_d(k)>0$ for $k\ge3$.

\subsection{The three-direction frame and ridge profiles}

Let $n_0,n_1,n_2$ be the unit vectors at angles $0$, $2\pi/3$ and $-2\pi/3$:
\[
n_0=(1,0),\qquad n_1=\Bigl(-\frac12,\frac{\sqrt3}{2}\Bigr),\qquad
n_2=\Bigl(-\frac12,-\frac{\sqrt3}{2}\Bigr),
\]
and let $t_c$ be $n_c$ rotated by $\pi/2$.

\begin{lemma}[Frame identity]\label{lem:frame}
For all $h\in\R^2$,
\begin{equation}\label{eq:frame}
\sum_{c=0}^{2}n_c=0,\qquad
\sum_{c=0}^{2}\ip{n_c}{h}^{2}=\frac32\abs{h}^{2},\qquad
\abs{\ip{n_a}{t_b}}=\frac{\sqrt3}{2}\quad(a\ne b).
\end{equation}
\end{lemma}

\begin{proof}
The first identity is $\cos0+\cos(2\pi/3)+\cos(-2\pi/3)=1-\frac12-\frac12=0$ and the
same for the second coordinate. For the second, write $h=(h_1,h_2)$; then
$\ip{n_1}{h}^{2}+\ip{n_2}{h}^{2}=\frac12h_1^{2}+\frac32h_2^{2}$, and adding
$h_1^{2}=\ip{n_0}{h}^{2}$ gives $\frac32(h_1^{2}+h_2^{2})$. The third is
$\abs{\sin(\theta_a-\theta_b)}=\sin(2\pi/3)=\sqrt3/2$.
\end{proof}

\begin{definition}[Ridges]\label{def:ridge}
Let $L=27/5$, $D=22/5$ and $g(s)=e^{-s^{2}/2}$. For $c\in\{0,1,2\}$ and $i\in\Z$ put
\[
b_{c,i}=L\Bigl(i+\frac12\mathbf 1_{\{c=2\}}\Bigr),\qquad
r_{c,i}(x)=\ip{n_c}{x}-b_{c,i},\qquad
\varphi_{c,i}(x)=g\bigl(r_{c,i}(x)\bigr).
\]
We call $(c,i)$ a \emph{ridge} and $\varphi_{c,i}$ its \emph{profile}.
\end{definition}

We also use the functions
\begin{equation}\label{eq:qpsi}
q(s)=s\,g(s),\qquad \psi(s)=(s^{2}-1)g(s),
\qquad\text{so that}\qquad g'(s)=-q(s),\quad g''(s)=\psi(s).
\end{equation}
The constants $b,r,P,Q,\rho$ are fixed in Section~\ref{sec:planar}.

\subsection{Persistence and scaling of nondegenerate modes}

\begin{lemma}[Persistence]\label{lem:persist}
Let $U\subseteq\R^d$ be open, $x_0\in U$, and let $f\in C^{2}(U)$ have a nondegenerate
mode at $x_0$. Let $f_n\in C^{2}(U)$ converge to $f$ in $C^{2}$ on a neighborhood of
$x_0$. Then for all sufficiently large $n$ the function $f_n$ has a nondegenerate mode
$x_n$, and $x_n\to x_0$. More precisely, there are $r,c>0$ such that for all large $n$,
$f_n$ has a unique critical point $x_n$ in $B(x_0,r)$, and $D^{2}f_n(x)\le-\frac c2 I$
on $B(x_0,r)$; in particular $x_n$ is a nondegenerate mode.
\end{lemma}

\begin{proof}
Since $D^{2}f(x_0)$ is negative definite, choose $r>0$ and $c>0$ such that
$D^{2}f(z)[h,h]\le-c\abs{h}^{2}$ for all $z$ with $\abs{z-x_0}\le r$ and all $h$.
Choose $n_0$ so that for $n\ge n_0$, on $B(x_0,r)$,
\[
\sup\abs{D^{2}f_n-D^{2}f}\le\frac c4,\qquad
\abs{\nabla f_n(x_0)}\le\frac{cr}{16}.
\]
Then $D^{2}f_n(z)\le-\frac c2 I$ on $B(x_0,r)$ by the triangle inequality. For
$\abs{y-x_0}=r$, Taylor's formula with integral remainder along the segment gives
\[
f_n(y)\le f_n(x_0)+\ip{\nabla f_n(x_0)}{y-x_0}-\frac c4\abs{y-x_0}^{2}
\le f_n(x_0)+\frac{cr^{2}}{16}-\frac{cr^{2}}{4}<f_n(x_0).
\]
The same estimate applies to every $y$ with $\abs{y-x_0}=r$, so the maximum of the
continuous function $f_n$ on the compact ball $\overline B(x_0,r)$ is attained at an
interior point $x_n$. There $\nabla f_n(x_n)=0$. Since $D^{2}f_n\le-\frac c2 I$ on the
ball, $D^{2}f_n(x_n)$ is negative definite, so $x_n$ is a nondegenerate mode.
Strict concavity on the ball makes the critical point unique. Finally, since $x_n$
maximises $f_n$ on the ball, $f_n(x_n)\ge f_n(x_0)$; on the other hand, Taylor's formula
along the segment from $x_0$ to $x_n$, using $D^{2}f_n\le-\frac c2 I$, gives
\[
f_n(x_n)\le f_n(x_0)+\ip{\nabla f_n(x_0)}{x_n-x_0}-\frac c4\abs{x_n-x_0}^{2}
\le f_n(x_0)+\abs{\nabla f_n(x_0)}\,\abs{x_n-x_0}-\frac c4\abs{x_n-x_0}^{2}.
\]
Hence $\abs{x_n-x_0}\le\frac4c\abs{\nabla f_n(x_0)}\to0$, because
$\nabla f_n(x_0)\to\nabla f(x_0)=0$ as $n\to\infty$. Thus $x_n\to x_0$.
\end{proof}

\begin{lemma}[Positive scaling]\label{lem:scaling}
Let $c>0$ and $f\colon U\to\R$. Then $x$ is a nondegenerate mode of $f$ if and only if
it is a nondegenerate mode of $cf$.
\end{lemma}

\begin{proof}
Derivatives of $cf$ are $c$ times the corresponding derivatives of $f$, so
$\nabla(cf)=c\nabla f$ vanishes at $x$ exactly when $\nabla f$ does, and
$D^{2}(cf)(x)=c\,D^{2}f(x)$ is negative definite exactly when $D^{2}f(x)$
is.
\end{proof}

Finally, if $f$ has at least $N$ nondegenerate modes and $N'\le N$, then $f$ has at least
$N'$ nondegenerate modes: one restricts the injection to the first $N'$ points. We use
this without comment below.
\section{The planar construction}\label{sec:planar}

This section proves Theorem~\ref{thm:formal}(c). Fix $K\ge1$, the largest prefix length
under consideration. Throughout the section
\begin{equation}\label{eq:constants}
L=\frac{27}{5},\qquad D=\frac{22}{5},\qquad b=\frac{9}{50},\qquad
r=\frac{1}{800},\qquad P=\frac{2}{799},\qquad Q=\frac{5}{8789},\qquad
\rho=\frac{1}{25},
\end{equation}
and $g(s)=e^{-s^{2}/2}$, $q(s)=s\,g(s)$, $\psi(s)=(s^{2}-1)g(s)$, so that
$g'=-q$ and $g''=\psi$ as in \eqref{eq:qpsi}.

\subsection{The ordered list of ridges}\label{sec:list}

For $k=1,2$ put $I_0(1)=\{0\}$, $I_1(1)=I_2(1)=\emptyset$ and
$I_0(2)=I_1(2)=\{0\}$, $I_2(2)=\emptyset$. For $k\ge3$ let
$I_0(k),I_1(k),I_2(k)\subseteq\Z$ be finite integer intervals, the
\emph{prefix intervals}, defined as follows. Start at $k=3$ with
$I_0(3)=I_1(3)=I_2(3)=\{0\}$. For $k\ge4$, put $c_k=(k-1)\bmod 3$ and set
$I_c(k)=I_c(k-1)$ for $c\ne c_k$, while
\[
I_{c_k}(k)=
\begin{cases}
I_{c_k}(k-1)\cup\{\min I_{c_k}(k-1)-1\}, & k\ \text{even},\\[2pt]
I_{c_k}(k-1)\cup\{\max I_{c_k}(k-1)+1\}, & k\ \text{odd}.
\end{cases}
\]
The prefix set is $\mathcal P_k=\{(c,i): c\in\{0,1,2\},\ i\in I_c(k)\}$; it has $k$
elements for every $k\ge1$. The first three terms of the list are
$(0,0),(1,0),(2,0)$, and for $j\ge4$ the label added at step $j$ is the new endpoint of
$I_{c_j}(j)$. The sequence of ridges
in this order is $\bigl((c,i)\bigr)_{(c,i)\in\mathcal P_K}$; a prefix of length $k\le K$
is exactly $\mathcal P_k$. For $k\ge3$ write $a_c(k)=\abs{I_c(k)}$ and
$\ell_c(k)=\min I_c(k)$; for $k=1,2$ we use only the cardinalities
$a_c(k)=\abs{I_c(k)}$ from the definitions above.

\begin{lemma}[Prefix bookkeeping]\label{lem:prefix}
For every $k\ge3$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
\item $a_0(k),a_1(k),a_2(k)$ differ by at most $1$ and sum to $k$. More precisely, if
$k=3m+r$ with $r\in\{0,1,2\}$, then
\[
(a_0(k),a_1(k),a_2(k))=(m+\mathbf 1_{r\ge1},\ m+\mathbf 1_{r\ge2},\ m).
\]
\item $\ell_0(k)+\ell_1(k)+\ell_2(k)=1-\lfloor k/2\rfloor$.
\item $0\in I_c(k)$ for every $c\in\{0,1,2\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
At $k=3$ all three intervals are $\{0\}$: (i)--(iii) hold. For $k\ge4$ the family
$c_k=(k-1)\bmod3$ runs through $0,1,2,0,1,2,\dots$ as $k=4,5,6,7,8,9,\dots$. Hence every
block of three consecutive steps adds one index to each family; this gives the stated
formula for $(a_0,a_1,a_2)$ and in particular (i). Each added index is smaller than the
current minimum exactly when $k$ is even, so the sum of the left endpoints decreases by
$1$ for each even $k\ge4$. The number of such $k$ in $\{4,\dots,k\}$ is
$\lfloor k/2\rfloor-1$, and it is $0$ for $k=3$; hence the sum of the left endpoints is
$1-\lfloor k/2\rfloor$, proving (ii). Since the intervals only grow and start from
$\{0\}$, (iii) holds.
\end{proof}

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}
\clip (0,0) rectangle (9.660,9.754);
\draw[line width=0.42pt,black!42] (3.696,-19.668) -- (3.696,30.732);
\draw[line width=0.42pt,black!42] (5.964,-19.668) -- (5.964,30.732);
\draw[line width=0.42pt,black!42] (8.232,-19.668) -- (8.232,30.732);
\draw[line width=0.42pt,black!42] (28.922,16.168) -- (-14.726,-9.032);
\draw[line width=0.42pt,black!42] (27.788,18.132) -- (-15.860,-7.068);
\draw[line width=0.42pt,black!42] (26.654,20.096) -- (-16.994,-5.104);
\draw[line width=0.42pt,black!42] (-15.293,19.114) -- (28.355,-6.086);
\draw[line width=0.42pt,black!42] (-16.427,17.150) -- (27.221,-8.050);
\draw[line width=0.42pt,black!42] (-17.561,15.186) -- (26.087,-10.014);
\fill[accent] (3.696,1.603) circle (1.70pt); \draw[white,line width=0.3pt] (3.696,1.603) circle (1.70pt);
\fill[accent] (3.696,4.222) circle (1.70pt); \draw[white,line width=0.3pt] (3.696,4.222) circle (1.70pt);
\fill[accent] (3.696,6.841) circle (1.70pt); \draw[white,line width=0.3pt] (3.696,6.841) circle (1.70pt);
\fill[accent] (5.964,2.913) circle (1.70pt); \draw[white,line width=0.3pt] (5.964,2.913) circle (1.70pt);
\fill[accent] (5.964,5.532) circle (1.70pt); \draw[white,line width=0.3pt] (5.964,5.532) circle (1.70pt);
\fill[accent] (5.964,8.151) circle (1.70pt); \draw[white,line width=0.3pt] (5.964,8.151) circle (1.70pt);
\fill[accent] (8.232,4.222) circle (1.70pt); \draw[white,line width=0.3pt] (8.232,4.222) circle (1.70pt);
\fill[accent] (8.232,6.841) circle (1.70pt); \draw[white,line width=0.3pt] (8.232,6.841) circle (1.70pt);
\fill[accent] (8.232,9.460) circle (1.70pt); \draw[white,line width=0.3pt] (8.232,9.460) circle (1.70pt);
\fill[accent] (3.696,8.151) circle (1.70pt); \draw[white,line width=0.3pt] (3.696,8.151) circle (1.70pt);
\fill[accent] (3.696,5.532) circle (1.70pt); \draw[white,line width=0.3pt] (3.696,5.532) circle (1.70pt);
\fill[accent] (3.696,2.913) circle (1.70pt); \draw[white,line width=0.3pt] (3.696,2.913) circle (1.70pt);
\fill[accent] (5.964,6.841) circle (1.70pt); \draw[white,line width=0.3pt] (5.964,6.841) circle (1.70pt);
\fill[accent] (5.964,4.222) circle (1.70pt); \draw[white,line width=0.3pt] (5.964,4.222) circle (1.70pt);
\fill[accent] (5.964,1.603) circle (1.70pt); \draw[white,line width=0.3pt] (5.964,1.603) circle (1.70pt);
\fill[accent] (8.232,5.532) circle (1.70pt); \draw[white,line width=0.3pt] (8.232,5.532) circle (1.70pt);
\fill[accent] (8.232,2.913) circle (1.70pt); \draw[white,line width=0.3pt] (8.232,2.913) circle (1.70pt);
\fill[accent] (8.232,0.294) circle (1.70pt); \draw[white,line width=0.3pt] (8.232,0.294) circle (1.70pt);
\fill[accent] (9.366,4.877) circle (1.70pt); \draw[white,line width=0.3pt] (9.366,4.877) circle (1.70pt);
\fill[accent] (7.098,3.568) circle (1.70pt); \draw[white,line width=0.3pt] (7.098,3.568) circle (1.70pt);
\fill[accent] (4.830,2.258) circle (1.70pt); \draw[white,line width=0.3pt] (4.830,2.258) circle (1.70pt);
\fill[accent] (7.098,6.186) circle (1.70pt); \draw[white,line width=0.3pt] (7.098,6.186) circle (1.70pt);
\fill[accent] (4.830,4.877) circle (1.70pt); \draw[white,line width=0.3pt] (4.830,4.877) circle (1.70pt);
\fill[accent] (2.562,3.568) circle (1.70pt); \draw[white,line width=0.3pt] (2.562,3.568) circle (1.70pt);
\fill[accent] (4.830,7.496) circle (1.70pt); \draw[white,line width=0.3pt] (4.830,7.496) circle (1.70pt);
\fill[accent] (2.562,6.186) circle (1.70pt); \draw[white,line width=0.3pt] (2.562,6.186) circle (1.70pt);
\fill[accent] (0.294,4.877) circle (1.70pt); \draw[white,line width=0.3pt] (0.294,4.877) circle (1.70pt);
\fill[rust] (3.318,3.568) circle (2.15pt); \draw[white,line width=0.35pt] (3.318,3.568) circle (2.15pt);
\fill[rust] (3.318,6.186) circle (2.15pt); \draw[white,line width=0.35pt] (3.318,6.186) circle (2.15pt);
\fill[rust] (5.586,2.258) circle (2.15pt); \draw[white,line width=0.35pt] (5.586,2.258) circle (2.15pt);
\fill[rust] (5.586,4.877) circle (2.15pt); \draw[white,line width=0.35pt] (5.586,4.877) circle (2.15pt);
\fill[rust] (5.586,7.496) circle (2.15pt); \draw[white,line width=0.35pt] (5.586,7.496) circle (2.15pt);
\fill[rust] (7.854,3.568) circle (2.15pt); \draw[white,line width=0.35pt] (7.854,3.568) circle (2.15pt);
\fill[rust] (7.854,6.186) circle (2.15pt); \draw[white,line width=0.35pt] (7.854,6.186) circle (2.15pt);
\fill[plum] (4.074,2.258) circle (2.15pt); \draw[white,line width=0.35pt] (4.074,2.258) circle (2.15pt);
\fill[plum] (4.074,4.877) circle (2.15pt); \draw[white,line width=0.35pt] (4.074,4.877) circle (2.15pt);
\fill[plum] (4.074,7.496) circle (2.15pt); \draw[white,line width=0.35pt] (4.074,7.496) circle (2.15pt);
\fill[plum] (6.342,3.568) circle (2.15pt); \draw[white,line width=0.35pt] (6.342,3.568) circle (2.15pt);
\fill[plum] (6.342,6.186) circle (2.15pt); \draw[white,line width=0.35pt] (6.342,6.186) circle (2.15pt);
\fill[plum] (8.610,4.877) circle (2.15pt); \draw[white,line width=0.35pt] (8.610,4.877) circle (2.15pt);
\end{scope}
\draw[softborder,line width=0.5pt] (0,0) rectangle (9.660,9.754);
\node[font=\scriptsize,align=center,inner sep=1pt] at (4.83,-1.08) {%
  \tikz[baseline=-0.55ex]\fill[accent] (0,0) circle (1.70pt);\ crossings: $27$\qquad
  \tikz[baseline=-0.55ex]\fill[rust] (0,0) circle (2.15pt);\ triangles, $\sigma=-9/10$: $7$\\[2pt]
  \tikz[baseline=-0.55ex]\fill[plum] (0,0) circle (2.15pt);\ triangles, $\sigma=+9/10$: $6$};
\end{tikzpicture}
\caption{The $k=9$ prefix of the planar list: three ridges in each of the three
directions, with lattice spacing $L=27/5$ and the half-step shift in family $2$.
Crossings are blue; triangle centres with $\sigma=-9/10$ are rust and those with
$\sigma=+9/10$ are plum. The picture is computed from the definitions of
Section~\ref{sec:list}; it contains $27$ crossings and $13$ triangle centres.}
\label{fig:geom}
\end{figure}

For $k\le K$ let
\[
F_k(x)=\sum_{(c,i)\in\mathcal P_k}\varphi_{c,i}(x)
=\sum_{c=0}^{2}\sum_{i\in I_c(k)}g\bigl(r_{c,i}(x)\bigr)
\]
be the \emph{ridge sum} of the prefix.

\subsection{Crossings and triangles}\label{sec:crossings}

\begin{lemma}[Crossings]\label{lem:cross}
Let $a\ne a'$ be in $\{0,1,2\}$, let $i_a\in I_a(k)$ and $i_{a'}\in I_{a'}(k)$, and let
$c$ be the third family. There is a unique point $p\in\R^2$ with
$r_{a,i_a}(p)=r_{a',i_{a'}}(p)=0$. At this point:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
\item $r_{c,i}(p)\in L(\Z+\frac12)$ for every $i\in\Z$; in particular
$\abs{r_{c,i}(p)}\ge L/2=27/10$ for all $i$.
\item In the affine coordinates $(u,v)=(r_{a,i_a}(x),r_{a',i_{a'}}(x))$, on the square
$\abs{u},\abs{v}\le b$, the two third-family residuals of smallest modulus are $-s$ and
$L-s$, where $s=L/2+u+v$. Both lie in $[117/50,153/50]$ in absolute value, and one of
them has modulus at least $27/10$.
\item Every other third-family residual, indexed at slot distance $n\ge1$ from the two
nearest, has modulus at least $L(n+\frac12)-2b\ge Ln\ge Dn$.
\end{enumerate}
\end{lemma}

\begin{proof}
The linear map $x\mapsto(\ip{n_a}{x},\ip{n_{a'}}{x})$ is invertible because
$\det(n_a,n_{a'})=\pm\sqrt3/2\ne0$. Hence there is a unique $p$ with
$\ip{n_a}{p}=b_{a,i_a}$ and $\ip{n_{a'}}{p}=b_{a',i_{a'}}$. Since $n_c=-(n_a+n_{a'})$ by
\eqref{eq:frame},
\[
r_{c,i}(p)=-\bigl(b_{a,i_a}+b_{a',i_{a'}}+b_{c,i}\bigr).
\]
Exactly one of $a,a',c$ equals $2$, so the sum of the three offsets equals
$L(i_a+i_{a'}+i+\frac12)$; this proves (i).

For (ii), write $\ip{n_a}{x}=\ip{n_a}{p}+u$ and $\ip{n_{a'}}{x}=\ip{n_{a'}}{p}+v$; then
$\ip{n_c}{x}=\ip{n_c}{p}-(u+v)$ and therefore
$r_{c,i}(x)=r_{c,i}(p)-(u+v)$ for every $i$. The two elements of $L(\Z+\frac12)$
closest to $0$ are $\pm L/2$; shifting them by $-(u+v)$ gives
$-L/2-(u+v)=-s$ and $L/2-(u+v)=L-s$ with $s=L/2+u+v$. Since $\abs{u+v}\le 2b=9/25$,
\[
s\in\Bigl[\frac{27}{10}-\frac{18}{50},\frac{27}{10}+\frac{18}{50}\Bigr]
=\Bigl[\frac{117}{50},\frac{153}{50}\Bigr],
\]
and the same holds for $L-s$. As $s+(L-s)=L=27/5$, one of them is at least $27/10$.

For (iii), the remaining values of $L(\Z+\frac12)$ have modulus at least
$L(1+\frac12),L(2+\frac12),\dots$, and shifting by $-(u+v)$ with $\abs{u+v}\le2b$
gives modulus at least $L(n+\frac12)-2b$ for the $n$-th slot beyond the two nearest.
Finally $L(n+\frac12)-2b=Ln+117/50\ge Ln\ge Dn$ because $L>D$ and $n\ge1$.
\end{proof}

\begin{lemma}[Triangles]\label{lem:tri}
Let $(i_0,i_1,i_2)\in I_0(k)\times I_1(k)\times I_2(k)$ satisfy
$i_0+i_1+i_2\in\{0,-1\}$. There is a unique $p\in\R^2$ with
\[
r_{0,i_0}(p)=r_{1,i_1}(p)=r_{2,i_2}(p)=:\sigma,
\]
and $\sigma=-9/10$ when $i_0+i_1+i_2=0$, respectively $\sigma=+9/10$ when
$i_0+i_1+i_2=-1$. At this point
\begin{equation}\label{eq:triple-cancel}
\sum_{c=0}^{2}g'\bigl(r_{c,i_c}(p)\bigr)n_c=0.
\end{equation}
\end{lemma}

\begin{proof}
Put $f_c(x)=\ip{n_c}{x}-b_{c,i_c}$. For every $x$,
$\sum_c f_c(x)=-\sum_c b_{c,i_c}=-L(i_0+i_1+i_2+\frac12)$, using $\sum_c n_c=0$. If
$i_0+i_1+i_2=0$ this sum is $-L/2$, and if it is $-1$ the sum is $+L/2$; in both cases
$\sigma=-\frac13\sum_c b_{c,i_c}$ equals $\mp L/6=\mp9/10$. Since $n_0,n_1$ are linearly
independent, there is a unique $p$ with $f_0(p)=f_1(p)=\sigma$; then
$f_2(p)=3\sigma-2\sigma=\sigma$. Finally $g'=-q$, so
$\sum_c g'(r_{c,i_c}(p))n_c=-q(\sigma)\sum_c n_c=0$.
\end{proof}

\begin{lemma}[Counting the triangles]\label{lem:tri-count}
For every $k\ge3$ the number of triples
$(i_0,i_1,i_2)\in I_0(k)\times I_1(k)\times I_2(k)$ with
$i_0+i_1+i_2\in\{0,-1\}$ equals
\[
T(k)=\lfloor k^2/2\rfloor-\lceil k^2/3\rceil.
\]
\end{lemma}

\begin{proof}
Put $H=\lfloor k/2\rfloor$ and write $\ell_c=\min I_c(k)$, $a_c=\abs{I_c(k)}$. By
Lemma~\ref{lem:prefix}, $\ell_0+\ell_1+\ell_2=1-H$. Set $x_c=i_c-\ell_c$; then
$0\le x_c<a_c$ and the condition $i_0+i_1+i_2\in\{0,-1\}$ becomes
$x_0+x_1+x_2\in\{H-1,H-2\}$.

The number of nonnegative triples with sum $H-1$ or $H-2$ and no upper bounds is
$\binom{H+1}{2}+\binom{H}{2}=H^2$, counting a negative level as empty. For $k\ge3$ we
have $a_c\le\lceil k/3\rceil\le H$, so the triples with $x_c\ge a_c$ are in bijection
(by $x_c\mapsto x_c-a_c$) with all nonnegative triples of sum $H-1-a_c$ or $H-2-a_c$,
and their number is $(H-a_c)^2$. Two violations cannot occur simultaneously: if
$x_c\ge a_c$ and $x_{c'}\ge a_{c'}$ then
$x_0+x_1+x_2\ge a_c+a_{c'}=k-a_{c''}\ge k-H\ge H>H-1$. Hence the number of triples is
\[
H^2-\sum_{c=0}^{2}(H-a_c)^2
=2H(k-H)-\sum_{c=0}^{2}a_c^2 .
\]
Now $2H(k-H)=\lfloor k^2/2\rfloor$ for $k=2H$ and for $k=2H+1$. Writing $k=3q+r$ with
$r\in\{0,1,2\}$, the balanced lengths from Lemma~\ref{lem:prefix} give
$\sum_c a_c^2=3q^2+2rq+r=\lceil k^2/3\rceil$. This proves the formula.
\end{proof}

\subsection{Gaussian tails and elementary estimates}\label{sec:tails}

\begin{lemma}[Gaussian tails]\label{lem:tails}
Let $n\ge1$ and $\abs{s}\ge Dn$. Then $s^2e^{-s^2/2}\le r^n$ with $r=1/800$.
Consequently, if $J\subseteq\Z\setminus\{0\}$ is finite and $(u_j)_{j\in J}$ are real
numbers with $\abs{u_j}\ge D\abs{j}$ for $j\in J$, then
\begin{equation}\label{eq:tail-PQ}
\sum_{j\in J}\abs{u_j}e^{-u_j^2/2}\le\frac{5}{8789}=Q,
\qquad
\sum_{j\in J}u_j^2e^{-u_j^2/2}\le\frac{2}{799}=P .
\end{equation}
\end{lemma}

\begin{proof}
The function $t\mapsto t^2e^{-t^2/2}$ is decreasing for $t\ge\sqrt2$, and
$D=22/5>\sqrt2$. For $n\ge1$, using $n^2\le e^{2(n-1)}$ and $D^2>4$,
\[
(Dn)^2e^{-(Dn)^2/2}\le (D^2e^{-D^2/2})^n\Bigl(n^2e^{-D^2(n^2-n)/2}\Bigr)
\le (D^2e^{-D^2/2})^n .
\]
The elementary inequality $D^2e^{-D^2/2}\le1/800$ is equivalent to
$e^{D^2/2}\ge800D^2=15488$; since all terms of the exponential series are positive, the
degree-$16$ Taylor sum of $e^{D^2/2}$ already exceeds $15488$. This gives the first
claim. For the sums, use $u_j^2e^{-u_j^2/2}\le r^{\abs j}$ and sum over at most two
integers $j$ with a given absolute value:
\[
\sum_{j\in J}u_j^2e^{-u_j^2/2}\le2\sum_{n\ge1}r^n=\frac{2r}{1-r}=\frac{2}{799}=P.
\]
For the first inequality in \eqref{eq:tail-PQ}, use
$\abs{u_j}e^{-u_j^2/2}\le\abs{u_j}^{-1}u_j^2e^{-u_j^2/2}
\le (D\abs j)^{-1}r^{\abs j}$ and $1/\abs j\le1$:
\[
\sum_{j\in J}\abs{u_j}e^{-u_j^2/2}
\le\frac{2}{D}\sum_{n\ge1}r^n=\frac{2}{D}\cdot\frac{1}{799}=\frac{5}{8789}=Q.
\]
\end{proof}

\begin{lemma}[Elementary constants]\label{lem:numerics}
With the constants \eqref{eq:constants}:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
\item For $\abs{u}\le b$,
\[
\psi(u)\le-(1-b^2)(1-b^2/2)=-A,\qquad A=\frac{11899061}{12500000}=0.95192488.
\]
\item For $t\ge117/50$ the functions $q$ and $\psi$ are decreasing and positive, with
\[
q(117/50)<\frac{153}{1000},\qquad \psi(117/50)<\frac{3}{10},\qquad
\psi(27/10)<\frac{1}{6}.
\]
\item $b(1-b^2/2)=0.177084>0.153+3Q$.
\item $A-3P-2\bigl(\frac{3}{10}+\frac{1}{6}\bigr)
=\frac{332049217}{29962500000}=0.01108216\ldots>0$.
\item With $a=47/50$ and the degree-three Taylor lower bound
$e^{-z}\ge1-z+z^2/2-z^3/6$,
\[
\frac32(1-a^2)e^{-a^2/2}-3P\ge0.10448277>\frac{1}{10}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For $\abs{u}\le b$, $u^2-1\le b^2-1<0$ and
$e^{-u^2/2}\ge1-u^2/2\ge1-b^2/2$; multiplying the negative number $u^2-1$ by the larger
positive number gives $\psi(u)\le(b^2-1)(1-b^2/2)=-A$.

(ii) We have $q'(t)=(1-t^2)e^{-t^2/2}<0$ for $t>1$ and
$\psi'(t)=t(3-t^2)e^{-t^2/2}<0$ for $t>\sqrt3$; and $117/50>\sqrt3$. The three
inequalities follow by bounding $e^{t^2/2}$ from below by its Taylor polynomial of
degree $7$, $7$ and $12$, respectively:
$q(t)\le t\big/\sum_{k=0}^{7}(t^2/2)^k/k!$, and similarly for $\psi$; the resulting
rational inequalities are checked exactly.

(iii) $b(1-b^2/2)=\frac{9}{50}(1-\frac{81}{5000})=0.177084$, and
$0.153+3Q=0.153+15/8789=0.1547066\ldots$.

(iv) and (v) are direct rational arithmetic. For (v) one uses
$e^{-z}\ge1-z+z^2/2-z^3/6$ for $z\ge0$ (alternating Taylor series, or integration of
the positive remainder), with $z=a^2/2$; the resulting rational number is
$0.10448277\ldots$, and $3P=6/799$.
\end{proof}

\subsection{The crossing square}\label{sec:crossing-mode}

\begin{lemma}[Crossing certificate]\label{lem:crossing-mode}
Let $a\ne a'$, $i_a\in I_a(k)$, $i_{a'}\in I_{a'}(k)$ and let $p$ be their crossing
(Lemma~\ref{lem:cross}). On the closed square
\[
Q_b=\{(u,v): \abs{u}\le b,\ \abs{v}\le b\}
\]
in the coordinates $u=r_{a,i_a}(x)$, $v=r_{a',i_{a'}}(x)$, the ridge sum $F_k$ has a unique
critical point; it lies in the interior of $Q_b$ and is a nondegenerate mode of $F_k$.
Moreover at every point of $Q_b$ the only labels $(c,i)\in\mathcal P_k$ with
$\abs{r_{c,i}(x)}<1$ are the two active labels $(a,i_a)$ and $(a',i_{a'})$.
\end{lemma}

\begin{proof}
The coordinates $(u,v)$ are affine and invertible because $n_a,n_{a'}$ are independent.
For $h\in\R^2$ write $U=\ip{n_a}{h}$, $V=\ip{n_{a'}}{h}$, so $\ip{n_c}{h}=-(U+V)$ by
\eqref{eq:frame}. Since each residual is affine,
\begin{equation}\label{eq:hess-formula}
D^2F_k(x)[h,h]=\sum_{(c,i)\in\mathcal P_k}\psi(r_{c,i}(x))\ip{n_c}{h}^2 .
\end{equation}

\emph{The two active families.} On $Q_b$ we have $\abs{u},\abs{v}\le b$, so
Lemma~\ref{lem:numerics}(i) gives $\psi(u),\psi(v)\le-A$. For the other indices of family
$a$, at distance $n=\abs{i-i_a}\ge1$, the residual is $u-L(i-i_a)$, so its modulus is at
least $Ln-b\ge Dn$ (because $(L-D)n\ge1>b$). By Lemma~\ref{lem:tails} (and the fact that
at most two indices lie at distance $n$), the sum of $\abs\psi$ over these terms is at
most $P$. The same holds in family $a'$. Therefore the contribution of the two active
families to \eqref{eq:hess-formula} is at most
\[
(-A+P)U^2+(-A+P)V^2 .
\]

\emph{The third family.} By Lemma~\ref{lem:cross}(ii), the two nearest residuals in
family $c$ are $-s$ and $L-s$ with $\abs{s},\abs{L-s}\in[117/50,153/50]$ and one of
them at least $27/10$. Since $\psi$ is even, positive and decreasing on $[117/50,\infty)$
(Lemma~\ref{lem:numerics}(ii)),
\[
\psi(-s)+\psi(L-s)=\psi(s)+\psi(L-s)\le\psi(117/50)+\psi(27/10)
<\frac{3}{10}+\frac{1}{6}.
\]
Every other residual in family $c$ has modulus at least $Ln\ge Dn$ by
Lemma~\ref{lem:cross}(iii), so the sum of $\abs\psi$ over these remaining terms is at
most $P$ by Lemma~\ref{lem:tails}. Hence the third family contributes at most
\[
\Bigl(\frac{3}{10}+\frac{1}{6}+P\Bigr)(U+V)^2 .
\]

Adding the three contributions and using $(U+V)^2\le2(U^2+V^2)$ gives
\[
\begin{aligned}
D^2F_k(x)[h,h]
&\le -(A-P)(U^2+V^2)+\Bigl(\frac{3}{10}+\frac{1}{6}+P\Bigr)(U+V)^2\\
&\le -\Bigl[A-P-2\Bigl(\frac{3}{10}+\frac{1}{6}+P\Bigr)\Bigr](U^2+V^2)\\
&= -\Bigl[A-3P-2\Bigl(\frac{3}{10}+\frac{1}{6}\Bigr)\Bigr](U^2+V^2)<0,
\end{aligned}
\]
because $A-3P-2(\frac{3}{10}+\frac{1}{6})>0$ by Lemma~\ref{lem:numerics}(iv). Thus
$D^2F_k$ is negative definite at every point of $Q_b$.

\emph{The maximum is interior.} On the face $u=b$, $\abs{v}\le b$, differentiate with
respect to $u$. The active $a$-term contributes $-q(b)\le-b(1-b^2/2)$; the other
$a$-terms contribute at most $Q$ in absolute value by Lemma~\ref{lem:tails}; the
$a'$-family is independent of $u$; and the third family contributes at most $0.153+Q$:
indeed, of its two nearest residuals $-s$ and $L-s$ (if present), the $u$-derivative
contribution is $q(-s)+q(L-s)=q(L-s)-q(s)$, whose absolute value is at most
$\max(q(s),q(L-s))<0.153$ because $0<q(t)<0.153$ for $t\ge117/50$; the remaining
$c$-terms contribute at most $Q$. Hence
\[
\partial_uF_k\le -b(1-b^2/2)+0.153+2Q<0
\]
by Lemma~\ref{lem:numerics}(iii) (the estimate holds a fortiori with $3Q$). So on the
face $u=b$ the function decreases as $u$ increases and therefore increases upon moving
inward. The same computation at $u=-b$ gives $\partial_uF_k>0$ (move inward by increasing
$u$), and the same holds on $v=\pm b$. Consequently the maximum of $F_k$ on the compact
square $Q_b$ is attained at an interior point; there $\nabla F_k=0$, and the Hessian is
negative definite, so this point is a nondegenerate mode. Strict concavity (the Hessian
is negative definite on the convex square) makes it unique.

\emph{Small residuals.} At a point of $Q_b$, the active residuals are $u,v$ with
$\abs{u},\abs{v}\le b<1$. Every other index of family $a$ has residual modulus at least
$Ln-b\ge 5.22>1$, and likewise in family $a'$. In family $c$, the two nearest have modulus
at least $117/50>1$ and all others at least $D\ge22/5>1$. This proves the last assertion.
\end{proof}

\subsection{The triangle disc}\label{sec:triangle-mode}

\begin{lemma}[Triangle certificate]\label{lem:triangle-mode}
Let $(i_0,i_1,i_2)\in\mathcal P_k$ be a triangle triple as in Lemma~\ref{lem:tri}, with
centre $p$ and common residual $\sigma=\pm9/10$. On the closed disc
\[
\overline B(p,\rho),\qquad \rho=\frac{1}{25},
\]
the ridge sum $F_k$ has a unique critical point; it lies in the interior of the disc and
is a nondegenerate mode of $F_k$. At every point of the disc the only labels
$(c,i)\in\mathcal P_k$ with $\abs{r_{c,i}(x)}<1$ are the three active labels
$(0,i_0),(1,i_1),(2,i_2)$.
\end{lemma}

\begin{proof}
\emph{Residuals.} For $x\in\overline B(p,\rho)$ and the three active labels,
$\abs{r_{c,i_c}(x)-\sigma}=\abs{\ip{n_c}{x-p}}\le\rho$; since $\abs{\sigma}=9/10$ and
$\rho=1/25$, the active residual moduli lie in $[43/50,47/50]=[0.86,0.94]$. For another
index $i$ in family $c$, at distance $n=\abs{i-i_c}\ge1$, we have at $p$
$r_{c,i}(p)=\sigma-L(i-i_c)$, so its modulus is at least $Ln-9/10$; moving by at most
$\rho$ reduces this by at most $\rho$, hence
\[
\abs{r_{c,i}(x)}\ge Ln-\frac{9}{10}-\frac{1}{25}=Ln-\frac{47}{50}\ge Dn
\]
for $n\ge1$ (because $L-D=1>47/50$). In particular every other residual has modulus at
least $Dn\ge4.4>1$; this proves the assertion about small residuals.

\emph{Hessian.} Put $a=47/50$. For $\abs{t}\le a$ we have $\psi(t)\le\psi(a)
=-(1-a^2)e^{-a^2/2}$, because $\psi'(t)=t(3-t^2)e^{-t^2/2}>0$ on $(0,\sqrt3)$ and
$\psi(0)=-1<0$. By the frame identity \eqref{eq:frame}, the three active terms contribute
\[
\sum_{c=0}^{2}\psi(r_{c,i_c}(x))\ip{n_c}{h}^2
\le -(1-a^2)e^{-a^2/2}\sum_{c=0}^{2}\ip{n_c}{h}^2
=-\frac32(1-a^2)e^{-a^2/2}\abs{h}^2 .
\]
The remaining terms of each family have residual modulus at least $Dn$ and contribute at
most $P$ in absolute value to the sum of $\abs\psi$, so altogether they contribute at
most $\frac32P\abs{h}^2\le3P\abs{h}^2$. Hence for every $x\in\overline B(p,\rho)$ and
every $h\in\R^2$,
\[
D^2F_k(x)[h,h]\le
-\Bigl[\frac32(1-a^2)e^{-a^2/2}-3P\Bigr]\abs{h}^2
\le-\frac{1}{10}\abs{h}^2
\]
by Lemma~\ref{lem:numerics}(v).

\emph{Gradient at $p$.} Since $\nabla g(r_{c,i})=-q(r_{c,i})\,n_c$, we have
$\nabla F_k(p)=-\sum_{(c,i)}q(r_{c,i}(p))n_c$. The three active terms cancel exactly by
\eqref{eq:triple-cancel}; each family's remaining terms contribute at most $Q$ in
absolute value by Lemma~\ref{lem:tails}. Hence
\[
\abs{\nabla F_k(p)}\le3Q=\frac{15}{8789}<\frac{1}{500}=\frac{\rho}{20}.
\]

\emph{Boundary drop and conclusion.} Let $y$ with $\abs{y-p}=\rho$. Taylor's formula
along the segment from $p$ to $y$, using the Hessian bound and the gradient bound at
$p$, gives
\[
F_k(y)\le F_k(p)+\nabla F_k(p)\cdot(y-p)-\frac12\cdot\frac{1}{10}\abs{y-p}^2
\le F_k(p)+3Q\rho-\frac{\rho^2}{20}<F_k(p),
\]
because $3Q<\rho/20$. Hence the maximum of $F_k$ on the compact disc is attained at an
interior point, where $\nabla F_k=0$ and $D^2F_k\preceq-\frac{1}{10}I$, so it is a
nondegenerate mode. Since $D^2F_k$ is negative definite on the convex disc, $F_k$ is
strictly concave there and the critical point is unique.
\end{proof}

\subsection{Disjointness of the core regions}\label{sec:disjoint}

\begin{lemma}[Disjointness]\label{lem:disjoint}
For a fixed $k$, the open crossing squares of Lemma~\ref{lem:crossing-mode} (one for
every pair of labels from different families) and the open discs of
Lemma~\ref{lem:triangle-mode} (one for every triangle triple) are pairwise disjoint
subsets of $\R^2$.
\end{lemma}

\begin{proof}
For $x\in\R^2$ let $S(x)\subseteq\mathcal P_k$ be the set of labels $(c,i)\in\mathcal
P_k$ with $\abs{r_{c,i}(x)}<1$. By the last assertions of
Lemmas~\ref{lem:crossing-mode} and~\ref{lem:triangle-mode}, $S(x)$ is constant and equal
to the defining pair on each crossing square, and constant and equal to the defining
triple on each triangle disc. The map that sends a region to its defining set is
injective: crossing squares are indexed by unordered pairs of labels from two different
families, and triangle discs by triples containing one label from each family; these
label sets are all distinct. If two regions intersected, a point in the intersection
would have two different sets $S(x)$, a contradiction.
\end{proof}
\subsection{Same-family pairs: the fan perturbation}\label{sec:fan}

Fix $K\ge1$. For each $c\in\{0,1,2\}$ let $N_c=a_c(K)$ and enumerate the final index
set $I_c(K)$ increasingly as $j_{c,0}<\dots<j_{c,N_c-1}$. For $0\le i<N_c$ write
$\tilde b_{c,i}=b_{c,j_{c,i}}$; since consecutive integer indices differ by one,
\begin{equation}\label{eq:b-diff}
\tilde b_{c,\ell}-\tilde b_{c,i}=L(\ell-i)\qquad(0\le i,\ell<N_c).
\end{equation}
Set
\[
\gamma=20K,\qquad \alpha_i=\gamma^{i}\quad(0\le i<N_c),\qquad
w=\ip{n_c}{x},\quad z=\ip{t_c}{x},
\]
and for $\delta>0$ define the \emph{fan residual} and the \emph{fan sum}
\[
r_{c,i}^{\delta}(x)=
\frac{w+\delta\alpha_i z-\tilde b_{c,i}}{\sqrt{1+\delta^{2}\alpha_i^{2}}},
\qquad
F_{k,\delta}(x)=\sum_{(c,i)\in\mathcal P_k}g\bigl(r_{c,i}^{\delta}(x)\bigr)
\quad(1\le k\le K),
\]
where in $F_{k,\delta}$ the labels $(c,i)\in\mathcal P_k$ refer to the enumeration above.
Write $\tilde r_{c,i}(x)=\ip{n_c}{x}-\tilde b_{c,i}$; at $\delta=0$ we have
$r_{c,i}^{0}=\tilde r_{c,i}$ and $F_{k,0}=F_k$. Note that
\[
r_{c,i}^{\delta}(x)=\ip{n_{c,i}^{\delta}}{x}-\frac{\tilde b_{c,i}}{\sqrt{1+\delta^2\alpha_i^2}},
\qquad
n_{c,i}^{\delta}=\frac{n_c+\delta\alpha_i t_c}{\sqrt{1+\delta^2\alpha_i^2}},
\]
so the normals $n_{c,i}^\delta$ are unit vectors.

\begin{lemma}[C\texorpdfstring{$^2$}{2} convergence and persistence]\label{lem:fan-persist}
For every $k\le K$, $F_{k,\delta}\to F_k$ in $C^2$ on every compact subset of $\R^2$ as
$\delta\to0^{+}$. There is $\delta_1>0$ such that for $0<\delta<\delta_1$ and every
$k\le K$, all crossing-square and triangle-disc modes of $F_k$
(Lemmas~\ref{lem:crossing-mode} and~\ref{lem:triangle-mode}) persist as nondegenerate
modes of $F_{k,\delta}$ with the same small-residual label sets.
\end{lemma}

\begin{proof}
For a fixed label $(c,i)\in\mathcal P_K$ we have
$r_{c,i}^{\delta}\to\tilde r_{c,i}=\ip{n_c}{x}-\tilde b_{c,i}$ in $C^2$ on compacts because
$\sqrt{1+\delta^2\alpha_i^2}\to1$ and $\delta\alpha_i\to0$ for the finitely many labels
under consideration. Hence $g(r_{c,i}^{\delta})\to g(\tilde r_{c,i})$ in $C^2$, and summing
over the labels of $\mathcal P_k$ gives the first claim. The number of modes under
consideration is finite; choose pairwise disjoint balls around them, on which the
Hessian is negative definite and the boundary drop holds by the proofs of
Lemmas~\ref{lem:crossing-mode} and~\ref{lem:triangle-mode}. For each such ball the
convergence is uniform, so the persistence Lemma~\ref{lem:persist} gives a nondegenerate
mode of $F_{k,\delta}$ close to the original one for all small $\delta$. Shrinking
$\delta_1$ keeps the balls disjoint. The small-residual sets are stable because the
residuals converge uniformly on the balls and stay separated from $1$ (the active ones
are below $b<1$ or below $47/50<1$; all others are at least $D>1$).
\end{proof}

\begin{lemma}[Fan normal directions]\label{lem:fan-normals}
For every sufficiently small $\delta>0$ the $K$ unit normals
$n_{c,i}^{\delta}$ of the fan family are pairwise nonparallel.
\end{lemma}

\begin{proof}
For two labels in the same family, $i<j$,
\[
\ip{n_{c,i}^{\delta}}{n_{c,j}^{\delta}}
=\frac{1+\delta^2\alpha_i\alpha_j}{\sqrt{(1+\delta^2\alpha_i^2)(1+\delta^2\alpha_j^2)}}<1,
\]
because $(1+\delta^2\alpha_i\alpha_j)^2<(1+\delta^2\alpha_i^2)(1+\delta^2\alpha_j^2)$
is equivalent to $2\alpha_i\alpha_j<\alpha_i^2+\alpha_j^2$, i.e.\
$(\alpha_i-\alpha_j)^2>0$. For labels in different families, the scalar product tends to
$\ip{n_c}{n_{c'}}=\cos(2\pi/3)=-1/2$ as $\delta\to0$, so it is not $\pm1$ for small
$\delta$. Hence no two normals are parallel or antiparallel.
\end{proof}

\begin{lemma}[The escaping chart]\label{lem:fan-est}
Fix a family $c$, two labels $0\le i<j<N_c$, and a prefix $k\le K$ containing both.
Put $a=1/10$ and $Q_a=\{(u,v):\abs{u}\le a,\ \abs{v}\le a\}$. Define
\begin{equation}\label{eq:fan-chart}
u=w+\delta\alpha_i z-\tilde b_{c,i},\qquad v=w+\delta\alpha_j z-\tilde b_{c,j}.
\end{equation}
Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
\item The map $x\mapsto(u,v)$ is an invertible affine map, with
\[
\delta z=\frac{L(j-i)+v-u}{\alpha_j-\alpha_i},\qquad
w=\tilde b_{c,i}+u-\alpha_i\,\delta z .
\]
\item For every label $\ell$ of family $c$ present in $\mathcal P_k$,
$r_{c,\ell}^{\delta}=s_\ell/\sigma_\ell$, where
\[
\sigma_\ell=\sqrt{1+\delta^2\alpha_\ell^2},\qquad
s_\ell=u-L(\ell-i)+\beta_\ell\bigl(L(j-i)+v-u\bigr),\qquad
\beta_\ell=\frac{\alpha_\ell-\alpha_i}{\alpha_j-\alpha_i}.
\]
In particular $s_i=u$ and $s_j=v$.
\item For $\ell<j$, $\ell\ne i$, with $n=\abs{\ell-i}$ one has
$\abs{\beta_\ell}\le1/(\gamma-1)$ and $\abs{s_\ell}\ge Dn$ on $Q_a$; for $\ell>j$,
with $n=\gamma^{\ell-j}$, one has $n\le\beta_\ell\le n\gamma/(\gamma-1)$ and
$\abs{s_\ell}\ge Dn$ on $Q_a$. In both cases
$\norm{\nabla_{(u,v)}s_\ell}\le2n$, and at most three labels $\ell$ give the same
integer $n$.
\item The function
\[
H(u,v)=g(u)+g(v)+\sum_{\substack{\ell\text{ present in family }c\\ \ell\ne i,j}}g(s_\ell)
\]
satisfies $D^2H(u,v)\le-0.969\,I$ on $Q_a$, and on each face of $Q_a$ its
$(u,v)$-gradient points strictly inward. Hence $H$ has an interior nondegenerate mode
in $Q_a$.
\item For all sufficiently small $\delta>0$ the function $F_{k,\delta}$, expressed in
the chart \eqref{eq:fan-chart}, has a nondegenerate mode in $Q_a$. At this mode the only
labels of $\mathcal P_k$ with $\abs{r_{c',i'}^{\delta}}<1$ are $(c,i)$ and $(c,j)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The equations are linear in $(w,z)$, with determinant $\delta(\alpha_j-\alpha_i)>0$;
solving them gives the displayed formulas.

(ii) By \eqref{eq:fan-chart},
$w+\delta\alpha_\ell z-\tilde b_{c,\ell}
=\tilde b_{c,i}+u+(\alpha_\ell-\alpha_i)\delta z-\tilde b_{c,\ell}
=u-L(\ell-i)+\beta_\ell(L(j-i)+v-u)$
by \eqref{eq:b-diff}. Dividing by $\sigma_\ell$ gives
$r_{c,\ell}^{\delta}=s_\ell/\sigma_\ell$. For $\ell=i$ and $\ell=j$ we have
$\beta_i=0$, $\beta_j=1$, so $s_i=u$ and $s_j=v$.

(iii) Let first $\ell<j$, $\ell\ne i$, and $n=\abs{\ell-i}$.
If $\ell<i$ then $\alpha_\ell\le\alpha_i/\gamma$, while
$\alpha_j-\alpha_i\ge\alpha_i(\gamma-1)$ (since $j\ge i+1$); hence
$\abs{\beta_\ell}\le\alpha_i/(\alpha_i(\gamma-1))=1/(\gamma-1)$. If $i<\ell<j$ then
$\alpha_\ell\le\alpha_j/\gamma$ and
$\alpha_j-\alpha_i\ge\alpha_j(1-1/\gamma)$, so
$\beta_\ell\le1/(\gamma-1)$ as well. Since $\abs{L(j-i)+v-u}\le LK+2a$, we get
\[
\abs{s_\ell}\ge Ln-a-\frac{LK+2a}{\gamma-1}
\ge Ln-0.1-0.295>Dn
\]
(the last inequality uses $\gamma=20K\ge20$ and $(LK+2a)/(\gamma-1)\le0.295$).
Now let $\ell>j$ and $n=\gamma^{\ell-j}\ge\gamma=20K$. Then
$\beta_\ell=(n\alpha_j-\alpha_i)/(\alpha_j-\alpha_i)$ lies between $n$ and
$n/(1-1/\gamma)=n\gamma/(\gamma-1)$. Hence
\[
\abs{s_\ell}\ge\beta_\ell(L(j-i)-2a)-L(\ell-i)-a
\ge n(L-2a)-LK-a
\ge(5.2-0.27)n-0.1\ge Dn,
\]
because $LK\le Ln/\gamma=0.27n$ and $n\ge20$. For the gradient, from (ii),
\[
\partial_u s_\ell=1-\beta_\ell,\qquad \partial_v s_\ell=\beta_\ell,
\quad\text{so}\quad \norm{\nabla_{(u,v)}s_\ell}=\sqrt{(1-\beta_\ell)^2+\beta_\ell^2}.
\]
If $\ell<j$, then $\abs{\beta_\ell}\le1/(\gamma-1)$ and $n=\abs{\ell-i}\ge1$, so
\[
\norm{\nabla_{(u,v)}s_\ell}
\le\abs{1-\beta_\ell}+\abs{\beta_\ell}
\le1+2\abs{\beta_\ell}
\le1+\frac{2}{\gamma-1}<2\le2n .
\]
If $\ell>j$, then $\beta_\ell\ge n\ge20$, so
$\sqrt{(1-\beta_\ell)^2+\beta_\ell^2}<\sqrt2\,\beta_\ell
\le\sqrt2\,n\gamma/(\gamma-1)\le\frac{20\sqrt2}{19}n<2n$.
For $\ell<j$ there are at most two labels at a given distance $n=\abs{\ell-i}$, and
for $\ell>j$ the map $\ell\mapsto\gamma^{\ell-j}$ is injective; hence at most three
labels give a given $n$.

(iv) For $\abs{u},\abs{v}\le a$ we have
$\psi(u),\psi(v)\le-(1-a^2)(1-a^2/2)=-0.98505$ by the argument of
Lemma~\ref{lem:numerics}(i) with $a$ in place of $b$. For an inactive term
$g(s_\ell)$, since $s_\ell$ is affine in $(u,v)$,
\[
\nabla_{(u,v)}(g(s_\ell))=-q(s_\ell)\nabla s_\ell,\qquad
D^2_{(u,v)}(g(s_\ell))=\psi(s_\ell)\,\nabla s_\ell\nabla s_\ell^{\top}.
\]
With $\abs{s_\ell}\ge Dn$ from (iii) and $\norm{\nabla s_\ell}\le2n$ we get, using
$\abs{s_\ell^2-1}e^{-s_\ell^2/2}\le s_\ell^2e^{-s_\ell^2/2}\le r^n$ and
$\abs{s_\ell}e^{-s_\ell^2/2}\le r^n/(Dn)$
(proof of Lemma~\ref{lem:tails}),
\[
\abs{\psi(s_\ell)}\norm{\nabla s_\ell}^2\le4n^2r^n,\qquad
\abs{\nabla(g(s_\ell))}\le\frac{2n r^n}{Dn}=\frac{2r^n}{D}.
\]
Summing over the at most three labels per $n$,
\[
\sum_{\ell\ne i,j}\norm{D^2_{(u,v)}(g(s_\ell))}
\le12\sum_{n\ge1}n^2r^n<0.016,\qquad
\sum_{\ell\ne i,j}\norm{\nabla_{(u,v)}(g(s_\ell))}
\le\frac{6}{D}\sum_{n\ge1}r^n<0.002.
\]
Hence on $Q_a$,
$D^2H\le-0.98505I+0.016I=-0.96905I\preceq-0.969I$. On the face $u=a$,
\[
\partial_uH=-q(a)+\partial_u\sum_{\ell\ne i,j}g(s_\ell)<-0.0995+0.002<0,
\]
and at $u=-a$ the derivative is $>0.0995-0.002>0$; here
$q(a)=ae^{-a^2/2}>a(1-a^2/2)=0.0995$. The same signs hold on the faces $v=\pm a$.
Thus the maximum of $H$ on the compact square $Q_a$ is interior; there $\nabla H=0$
and the Hessian is negative definite, so it is a nondegenerate mode.

(v) For a label $(c',\ell)$ with $c'\ne c$ we express $x$ in the orthonormal basis
$(n_c,t_c)$ as $x=w\,n_c+z\,t_c$. Then
$z=\delta z/\delta$, and on $Q_a$ the numerator of $\delta z$ is
$L(j-i)+v-u\ge L-2a=5.2>0$, so $z\ge c_0/\delta$ for a constant $c_0>0$. Also
$\abs{w}\le\abs{\tilde b_{c,i}}+a+\frac{LK+2a}{\gamma-1}$ is bounded. Since
$\ip{n_{c'}}{x}=w\ip{n_{c'}}{n_c}+z\ip{n_{c'}}{t_c}$ and
$\abs{\ip{n_{c'}}{t_c}}=\sqrt3/2$ by \eqref{eq:frame}, we obtain
$\abs{\ip{n_{c'}}{x}}\ge c_0'\delta^{-1}$ for small $\delta$. The offset
$\tilde b_{c',\ell}/\sigma_\ell$ is bounded. Since $x=w\,n_c+z\,t_c$ with $w$ bounded
and $z=\Theta(\delta^{-1})$, while $\alpha_\ell$ is fixed, the perturbation term
$\delta\alpha_\ell\ip{t_{c'}}{x}/\sigma_\ell$ is $O(\delta\cdot\delta^{-1})=O(1)$ and is
dominated by the main term $\Theta(\delta^{-1})$. Hence
$\abs{r_{c',\ell}^{\delta}}\ge c_0''/\delta$ for small $\delta$.
Derivatives with respect to $(u,v)$ contribute a factor $O(\delta^{-1})$. Since
exponential decay beats every power of $\delta^{-1}$, all terms of the other families
tend to $0$ in $C^2$ on compact subsets of $Q_a$.

We already saw that for labels of family $c$, $r_{c,\ell}^{\delta}=s_\ell/\sigma_\ell
\to s_\ell$ in $C^2$ (finitely many $\ell$, each $\sigma_\ell\to1$). Hence
$F_{k,\delta}$, in the chart \eqref{eq:fan-chart}, converges in $C^2$ on a neighborhood
of the mode of (iv) to $H$. By Lemma~\ref{lem:persist}, for small $\delta$ it has a
nondegenerate mode nearby, still inside $Q_a$. At that point the two labels $i,j$ have
residuals $u/\sigma_i$ and $v/\sigma_j$ of modulus at most $a+O(\delta)<1$; every other
label of family $c$ has $\abs{s_\ell}\ge Dn$ and $\sigma_\ell\to1$, so its residual
modulus exceeds $1$ for small $\delta$; and labels of other families have modulus at
least $c_0''/\delta>1$. This proves (v).
\end{proof}

\begin{proposition}[Mode count of the fan sum]\label{prop:fan-count}
There is $\delta_0>0$ such that for every $\delta\in(0,\delta_0)$ and every $1\le k\le K$
the fan sum $F_{k,\delta}$ has at least $\binom{k}{2}+T(k)$ nondegenerate modes.
\end{proposition}

\begin{proof}
Take $\delta_0$ small enough for Lemma~\ref{lem:fan-persist} and for
Lemma~\ref{lem:fan-est}(v) to hold for every pair and every prefix $k\le K$ (there are
finitely many). Fix $k\le K$. The crossing squares and triangle discs of
Sections~\ref{sec:crossing-mode}--\ref{sec:triangle-mode}
give, by disjointness, $\sum_{a<b}a_a(k)a_b(k)+T(k)$ distinct nondegenerate modes of
$F_k$; by Lemma~\ref{lem:fan-persist} they persist in $F_{k,\delta}$. For each unordered
pair of labels in the same family present in $\mathcal P_k$, Lemma~\ref{lem:fan-est}(v)
gives a nondegenerate mode of $F_{k,\delta}$ whose small-residual set is exactly that
pair. These fan modes are pairwise distinct (their small-residual sets differ) and are
distinct from the core modes (a core mode has its small residuals in two different
families or in all three families, whereas a fan mode has them in one family). The
number of same-family pairs is $\sum_c\binom{a_c(k)}{2}$, and
\[
\sum_{a<b}a_a(k)a_b(k)+\sum_{c=0}^{2}\binom{a_c(k)}{2}=\binom{k}{2},
\]
since both sides count the unordered pairs of the $k$ labels. Thus $F_{k,\delta}$ has
at least $\binom{k}{2}+T(k)$ nondegenerate modes.
\end{proof}

\subsection{From ridge profiles to Gaussian terms}\label{sec:transfer}

\begin{lemma}[Ridge-to-Gaussian transfer]\label{lem:transfer}
Let $K\ge1$ and let $r_1,\dots,r_K$ be residual functions of the form
$r_i(x)=\ip{n_i}{x}-b_i$ in $\R^2$, with unit normals $n_i$ pairwise nonparallel and
tangents $t_i$ obtained by rotating $n_i$ by $\pi/2$. For $1\le k\le K$ put
$F_k=\sum_{i=1}^{k}g(r_i)$ and let $N_k\ge0$ be integers. If every $F_k$ has at least
$N_k$ nondegenerate modes, then there exists $S_0\ge1$ such that for every $S\ge S_0$ the
Gaussian terms
\[
G_i(x)=\exp\Bigl(-\frac12 q_{P_i}(x-\mu_i)\Bigr),\quad
P_i=n_in_i^{\top}+\frac{1}{S^2}t_it_i^{\top},\quad
\mu_i=b_in_i+St_i,
\]
satisfy: for every $1\le k\le K$, the sum $\sum_{i=1}^{k}G_i$ has at least $N_k+k$
nondegenerate modes. Moreover, for large $S$ the first $N_k$ modes lie near the modes of
$e^{-1/2}F_k$, and the remaining $k$ lie at distance at most $1/4$ from $\mu_1,\dots
\mu_k$.
\end{lemma}

\begin{proof}
Each $P_i$ is symmetric positive definite (its eigenvalues are $1$ and $S^{-2}$), so
$G_i$ is a Gaussian term. A direct calculation using $\ip{n_i}{\mu_i}=b_i$ and
$\ip{t_i}{\mu_i}=S$ gives
\[
G_i(x)=\exp\Bigl(-\frac12\bigl(\ip{n_i}{x}-b_i\bigr)^2
-\frac{1}{2S^2}\bigl(\ip{t_i}{x}-S\bigr)^2\Bigr).
\]

\emph{Old modes persist.} On a compact set, write the exponent as
\[
-\frac12 r_i(x)^2-\frac{(\ip{t_i}{x})^2}{2S^2}+\frac{\ip{t_i}{x}}{S}-\frac12 .
\]
As $S\to\infty$ this converges in $C^2$ to $-\frac12r_i(x)^2-\frac12$, uniformly on the
compact set. Hence $\sum_{i\le k}G_i\to e^{-1/2}F_k$ in $C^2$ on every compact subset of
$\R^2$. By Lemma~\ref{lem:persist}, each of the finitely many selected modes of $F_k$
gives a nondegenerate mode of $\sum_{i\le k}G_i$ for large $S$, and these modes stay in
a fixed large ball.

\emph{$k$ new modes near the centres.} Fix $i\le k$ and write $x=\mu_i+y$ with
$\abs{y}\le1/4$. Put $A_i=n_in_i^{\top}+S^{-2}t_it_i^{\top}$ and
$Q_i=y^{\top}A_iy$. Then $Q_i\le\abs{y}^2\le1/16$ and
\[
G_i(\mu_i+y)=e^{-Q_i/2},\qquad
-\nabla^2G_i(\mu_i+y)=e^{-Q_i/2}\bigl(A_i-A_iyy^{\top}A_i\bigr).
\]
By Cauchy--Schwarz, $(v^{\top}A_iy)^2\le (v^{\top}A_iv)\,Q_i$ for every $v$, so
$A_i-A_iyy^{\top}A_i\succeq(1-Q_i)A_i$; since $e^{-Q_i/2}(1-Q_i)\ge1/2$ for
$Q_i\in[0,1/16]$ and $A_i\succeq S^{-2}I$,
\[
-\nabla^2G_i(\mu_i+y)\succeq\frac{1}{2S^2}I\qquad(\abs{y}\le1/4).
\]
At the centre $G_i(\mu_i)=1$. On the sphere $\abs{y}=1/4$ we have
$Q_i\ge S^{-2}\abs{y}^2=(16S^2)^{-1}$, and since $e^{-t}\le1-t/2$ for $t\in[0,1]$,
\[
G_i(\mu_i+y)=e^{-Q_i/2}\le1-\frac{Q_i}{4}\le1-\frac{1}{64S^2}.
\]

For $j\ne i$ and $x=\mu_i+y$, $\abs{y}\le1/4$,
\[
r_j(\mu_i+y)=\ip{n_j}{\mu_i}-b_j+\ip{n_j}{y}
=b_i\ip{n_j}{n_i}+S\ip{n_j}{t_i}-b_j+\ip{n_j}{y}.
\]
Because $n_j$ is not parallel to $n_i$, $\abs{\ip{n_j}{t_i}}>0$; hence
$\abs{r_j(\mu_i+y)}\ge c_{ij}S$ for all large $S$, uniformly in $\abs{y}\le1/4$. Then
$G_j$ and its first and second derivatives are $O((1+S)^2e^{-c_{ij}^2S^2/2})=o(S^{-2})$
on this ball. Therefore, for large $S$, on the ball
$\overline B(\mu_i,1/4)$:
\[
-\nabla^2\Bigl(\sum_{j\le k}G_j\Bigr)\succeq\frac{1}{4S^2}I,
\]
and on the boundary of the ball
$\sum_{j\le k}G_j(\mu_i+y)\le1-\frac{1}{64S^2}+o(S^{-2})<1+o(S^{-2})=\sum_{j\le k}G_j(\mu_i)$.
The sum is thus strongly concave on the ball and has a strict boundary drop, so it has a
unique critical point in the interior of the ball; there the Hessian is negative
definite, so the point is a nondegenerate mode.

\emph{Distinctness and the choice of $S$.} For $i\ne j$, $\mu_i-\mu_j=S(t_i-t_j)+O(1)$
and $t_i\ne t_j$ (the normals are pairwise nonparallel), so the balls
$B(\mu_i,1/4)$ are pairwise disjoint for large $S$ and lie outside the fixed ball that
contains all old modes. There are finitely many prefixes $k\le K$, finitely many old
modes and finitely many $i\le K$; choosing one sufficiently large $S$ makes all the
above statements hold simultaneously. For each $k$ this gives $N_k$ old modes and $k$
new ones, all distinct.
\end{proof}

\subsection{The planar simultaneous prefix bound}\label{sec:planar-concl}

\begin{proof}[Proof of Theorem~\ref{thm:formal}(c)]
Let $K\in\N$. For $K=0$ any $g\colon\N\to\Gterm_2$ satisfies the assertion vacuously;
assume $K\ge1$. Choose $\delta\in(0,\delta_0)$ as in Proposition~\ref{prop:fan-count}.
Then for every $1\le k\le K$ the fan sum $F_{k,\delta}$ has at least
$N_k:=\binom{k}{2}+T(k)$ nondegenerate modes. The unit normals of the fan residuals are
pairwise nonparallel by Lemma~\ref{lem:fan-normals}. Apply Lemma~\ref{lem:transfer} to
the first $K$ fan terms in list order, with these $N_k$. This gives $S\ge1$ and Gaussian
terms $G_1,\dots,G_K$ in $\R^2$ such that for every $1\le k\le K$ the prefix sum
$\sum_{i=1}^{k}G_i$ has at least $N_k+k$ nondegenerate modes. Extend $G$ arbitrarily to
a sequence $\N\to\Gterm_2$ by setting $G_i=G_K$ for $i\ge K$. For every $1\le k\le K$,
\[
N_k+k=\binom{k}{2}+k+T(k)=\binom{k+1}{2}+T(k)=B_2(k)+E_2(k),
\]
since $B_2(k)=\binom{k+1}{2}$ and $E_2(k)=T(k)$. This is the assertion for the sequence
$g=G$.
\end{proof}

For later use we record the two elementary identities just used:
\begin{equation}\label{eq:planar-count}
\binom{k}{2}+k=\binom{k+1}{2}=B_2(k),
\qquad T(k)=E_2(k)\quad(k\ge1).
\end{equation}
\section{Dimension lifting}\label{sec:lifting}

\subsection{Pang's lifting lemma}\label{sec:pang}

The following lemma is Lemma~2.1 of Pang \cite{Pang26}. We reproduce its proof, in the
notation of this paper, because it is the load-bearing step of
Theorem~\ref{thm:formal}(d). For readability we index the terms of the lemma from $1$ to
$K$; the formal statement in Theorem~\ref{thm:formal}(d) indexes them from $0$, which is
the same assertion after shifting the index.

\begin{lemma}[Pang's lifting lemma]\label{lem:pang}
Let $s,K\ge0$ (the case $K=0$ is vacuous). Let $g_1,\dots,g_K$ be Gaussian terms on $\R^s$ and let $N_1,\dots,N_K$
be nonnegative integers. Suppose that for every $1\le j\le K$ the sum
$P_j=\sum_{i=1}^{j}g_i$ has at least $N_j$ nondegenerate modes. Then there exist Gaussian
terms $G_1,\dots,G_K$ on $\R^{s+1}$ such that for every $1\le l\le K$, the sum
$\sum_{i=1}^{l}G_i$ has at least $\sum_{j=1}^{l}N_j$ nondegenerate modes.
\end{lemma}

\begin{proof}
For each $1\le j\le K$ choose $N_j$ distinct nondegenerate modes of $P_j$ and keep them
fixed. We first construct the terms for a parameter $\eps\in(0,1/2]$ and choose a
specific $\eps$ at the end. For $1\le i\le K$ and $(y,z)\in\R\times\R^s$ set
\begin{equation}\label{eq:pang-G}
G_i(y,z)=\exp\Bigl(-\frac{1}{2}\eps^{-6i}\bigl(y-\eps^{3i+1}\bigr)^2\Bigr)\,g_i(z).
\end{equation}
This is a Gaussian term on $\R^{s+1}$ (a positive multiple of a Gaussian density with
precision block $\mathrm{diag}(\eps^{-6i},P_i)$ and mean $(\eps^{3i+1},\mu_i)$).

Fix $1\le j\le l\le K$ and one of the chosen modes $z_*$ of $P_j$. Choose $r>0$ and
$\lambda>0$ such that, for all $z$ with $\norm{z-z_*}\le r$,
\begin{equation}\label{eq:pang-lambda}
g_j(z)\ge\lambda,\qquad
\sum_{i=1}^{j}\nabla^2g_i(z)=\nabla^2P_j(z)\preceq-\lambda I_s .
\end{equation}
This is possible because $g_j(z_*)>0$ and $\nabla^2P_j(z_*)$ is negative definite.

\emph{The factors near $y=\eps^{3j+1}$.} Write $y=\eps^{3j+1}(1+u)$ with $\abs{u}\le
\frac13$, and put
\[
H_i(u)=\exp\Bigl(-\frac12\eps^2\bigl[\eps^{3(j-i)}(1+u)-1\bigr]^2\Bigr),
\qquad\text{so that}\qquad G_i(y,z)=H_i(u)g_i(z).
\]
Differentiating with respect to $u$ gives
\[
H_i'(u)=-\eps^{3(j-i)+2}\bigl[\eps^{3(j-i)}(1+u)-1\bigr]H_i(u),
\]
\[
H_i''(u)=\eps^{6(j-i)+2}\Bigl(\eps^2\bigl[\eps^{3(j-i)}(1+u)-1\bigr]^2-1\Bigr)H_i(u).
\]
The estimates below are uniform for $\abs{u}\le\frac13$ as $\eps\to0$.

If $i<j$, then $\eps^{3(j-i)}\le\eps^3$, so
$\eps^2[\eps^{3(j-i)}(1+u)-1]^2=\eps^2+O(\eps^5)$ and Taylor's formula gives
\[
H_i=1-\frac12\eps^2+O(\eps^4),\qquad H_i'=O(\eps^5),\qquad H_i''=O(\eps^8).
\]
If $i=j$, then $H_j(u)=e^{-\eps^2u^2/2}$ and hence
\[
H_j=1-\frac12\eps^2u^2+O(\eps^4),\quad
H_j'=-\eps^2u+O(\eps^4),\quad
H_j''=-\eps^2+O(\eps^4).
\]
If $i>j$, put $X=\eps^{6(j-i)+2}=\eps^{-(6(i-j)-2)}$; then $X\ge\eps^{-4}\ge16$, and
$1+u-\eps^{3(i-j)}>\frac12$, \mbox{$\abs{1+u-\eps^{3(i-j)}}\le2$}. Hence
\[
H_i(u)\le e^{-X/8},\qquad
\abs{H_i'}\le2XH_i,\qquad
\abs{H_i''}\le X(4X+1)H_i=(4X^2+X)H_i,
\]
so
\[
\abs{H_i}+\abs{H_i'}+\abs{H_i''}
\le(1+3X+4X^2)e^{-X/8}\le5X^2e^{-X/8},
\]
using $1+3X\le X^2$ for $X\ge16$. Since $e^{X/8}\ge(X/8)^4/4!$ for $X>0$,
\[
X^2e^{-X/8}\le8^4\cdot4!\,X^{-2}
=8^4\cdot4!\,\eps^{12(i-j)-4}\le8^4\cdot4!\,\eps^8,
\]
because $i-j\ge1$ gives $12(i-j)-4\ge8$. Thus
$\abs{H_i}+\abs{H_i'}+\abs{H_i''}\le C\eps^8$ for a constant $C$ independent of
$u,\eps$.

Summing over $1\le i\le l$, we obtain, uniformly for $\abs{u}\le\frac13$ and $z$ in a
fixed compact neighborhood of $z_*$,
\begin{equation}\label{eq:pang-exp}
F_\eps(u,z):=\sum_{i=1}^{l}H_i(u)g_i(z)
=\Bigl(1-\frac12\eps^2\Bigr)P_j(z)+\frac12\eps^2(1-u^2)g_j(z)+O_{C^2}(\eps^4),
\end{equation}
and all first and second partial derivatives in $(u,z)$ satisfy the same expansion (the
error terms are $O(\eps^4)$ uniformly). Indeed the terms $i>j$ contribute $O(\eps^8)$,
the terms $i<j$ contribute $(1-\frac12\eps^2+O(\eps^4))\sum_{i<j}g_i$, and the $i=j$
term contributes $(1-\frac12\eps^2u^2+O(\eps^4))g_j$.

\emph{A new mode near each old mode.} From \eqref{eq:pang-exp},
\[
\partial_uF_\eps=-\eps^2u\,g_j(z)+O(\eps^4),\qquad
\nabla_zF_\eps=\nabla P_j(z)+O(\eps^2),
\]
\[
\partial_u^2F_\eps=-\eps^2g_j(z)+O(\eps^4),\quad
\partial_u\nabla_zF_\eps=-\eps^2u\,\nabla g_j(z)+O(\eps^4),\quad
\nabla_z^2F_\eps=\nabla^2P_j(z)+O(\eps^2).
\]
At $u=-\frac13$ we have $\partial_uF_\eps=\frac13\eps^2g_j(z)+O(\eps^4)>0$ for small
$\eps$; at $u=\frac13$ we have $\partial_uF_\eps=-\frac13\eps^2g_j(z)+O(\eps^4)<0$. On
the lateral boundary $\norm{z-z_*}=r$, since $\nabla P_j(z_*)=0$,
\[
(z-z_*)\cdot\nabla P_j(z)
=\int_0^1(z-z_*)^\top\nabla^2P_j\bigl(z_*+t(z-z_*)\bigr)(z-z_*)\,dt
\le-\lambda r^2,
\]
and hence $(z-z_*)\cdot\nabla_zF_\eps\le-\lambda r^2+O(\eps^2)<0$ for small $\eps$.
Thus the maximum of $F_\eps$ on the compact cylinder
$[-\frac13,\frac13]\times\overline B(z_*,r)$ is attained at an interior point
$(u_\eps,z_\eps)$; there $\partial_uF_\eps=0$ and $\nabla_zF_\eps=0$. Moreover
$z_\eps\to z_*$ as $\eps\to0$, because every limit point satisfies $\nabla P_j(z)=0$ in
the ball and $z_*$ is the unique critical point there by strict concavity
\eqref{eq:pang-lambda}.

At $(u_\eps,z_\eps)$ we conjugate the Hessian by $D_\eps=\mathrm{diag}(\eps^{-1},I_s)$:
\[
D_\eps\nabla^2_{(u,z)}F_\eps D_\eps
=\begin{pmatrix}
-g_j(z_\eps)+O(\eps^2) & -\eps u_\eps\nabla g_j(z_\eps)^\top+O(\eps^3)\\
-\eps u_\eps\nabla g_j(z_\eps)+O(\eps^3) & \nabla^2P_j(z_\eps)+O(\eps^2)
\end{pmatrix}
\longrightarrow
\begin{pmatrix}
-g_j(z_*) & 0\\
0 & \nabla^2P_j(z_*)
\end{pmatrix}
\]
as $\eps\to0$. By \eqref{eq:pang-lambda}, the limit is negative definite, with
$-g_j(z_*)\le-\lambda$ and $\nabla^2P_j(z_*)\preceq-\lambda I_s$; hence for small $\eps$
the conjugated Hessian is negative definite, and by congruence
$\nabla^2_{(u,z)}F_\eps$ is negative definite as well. Since $y=\eps^{3j+1}(1+u)$ is
an affine change of coordinates, $(\eps^{3j+1}(1+u_\eps),z_\eps)$ is a nondegenerate mode
of $\sum_{i=1}^{l}G_i$ for every $l\ge j$.

\emph{Distinctness and the choice of $\eps$.} For $1\le j\le l$ the extra coordinate of
the new mode lies in
\[
y=\eps^{3j+1}(1+u_\eps)\in\Bigl[\frac23\eps^{3j+1},\frac43\eps^{3j+1}\Bigr].
\]
For different $j$ these intervals are disjoint: for $j'=j+1$,
$\frac43\eps^{3(j+1)+1}=\frac43\eps^3\eps^{3j+1}<\frac23\eps^{3j+1}$ because
$\eps\le1/2$. For the same $j$, the $z$-coordinates lie in disjoint balls around the
distinct selected modes of $P_j$. There are finitely many choices of $l,j$ and of the
selected modes; choose one $\eps>0$ small enough that all the above conclusions hold
simultaneously. Summing over $1\le j\le l$ gives $\sum_{j=1}^{l}N_j$ distinct
nondegenerate modes of $\sum_{i=1}^{l}G_i$.

If $s=0$, the same proof applies with the $z$-variables omitted: the terms $g_i$ are
positive constants, \eqref{eq:pang-exp} is an expansion in $u$ alone, and the boundary
conditions in $u$ together with $\partial_u^2F_\eps=-\eps^2g_j+O(\eps^4)<0$ give an
interior nondegenerate mode.
\end{proof}

\subsection{The universal lower bound}\label{sec:universal}

\begin{lemma}[Hockey stick]\label{lem:hockey}
For all integers $d\ge2$ and $k\ge1$,
\[
\sum_{j=1}^{k}B_d(j)=B_{d+1}(k).
\]
\end{lemma}

\begin{proof}
Using $B_d(j)=\binom{j+d-1}{d}$ and Pascal's identity
$\binom{n}{d}+\binom{n}{d+1}=\binom{n+1}{d+1}$,
\[
\sum_{j=1}^{k}\binom{j+d-1}{d}
=\sum_{j=1}^{k}\Bigl[\binom{j+d}{d+1}-\binom{j+d-1}{d+1}\Bigr]
=\binom{k+d}{d+1}-\binom{d}{d+1}
=B_{d+1}(k),
\]
since $\binom{d}{d+1}=0$.
\end{proof}

\begin{proposition}[Universal lower bound]\label{prop:universal}
For every $d\ge2$ and every $K\in\N$ there is a sequence
$g\colon\N\to\Gterm_d$ such that for all $k$ with $1\le k\le K$ the function
$x\mapsto\sum_{i<k}g_i(x)$ has at least $B_d(k)+E_d(k)$ nondegenerate modes.
\end{proposition}

\begin{proof}
We argue by induction on $d\ge2$. For $d=2$ the assertion is
Theorem~\ref{thm:formal}(c) (proved in Section~\ref{sec:planar}). Suppose it holds for
some $d\ge2$ and let $K\in\N$. Choose $g\colon\N\to\Gterm_d$ for this $d$ and $K$ as in
the induction hypothesis, and set $N(j)=B_d(j)+E_d(j)$ for $j\in\N$. Then for every
$1\le j\le K$ the $j$-term prefix of $g$ has at least $N(j)$ nondegenerate modes, so
Lemma~\ref{lem:pang} (with $s=d$) produces $G\colon\N\to\Gterm_{d+1}$ such that for
every $1\le k\le K$ the $k$-term prefix of $G$ has at least
\[
\sum_{j=1}^{k}N(j)=\sum_{j=1}^{k}B_d(j)+\sum_{j=1}^{k}E_d(j)
=B_{d+1}(k)+E_{d+1}(k)
\]
nondegenerate modes. Here the first sum is Lemma~\ref{lem:hockey} and the second is the
definition of $E_{d+1}$ (for $d\ge2$). This completes the induction.
\end{proof}

This proves Theorem~\ref{thm:formal}(e), with Theorem~\ref{thm:formal}(d) established by
Lemma~\ref{lem:pang}; note that the lifting statement in
Theorem~\ref{thm:formal}(d) allows arbitrary $s$ and arbitrary mode counts $N(k)$, which
is exactly the content of Lemma~\ref{lem:pang} after the index shift.
\section{Arithmetic, mixtures, and the failure of the conjecture}\label{sec:arithmetic}

\subsection{The excess bounds}\label{sec:excess}

\begin{lemma}[Base bounds]\label{lem:base-bounds}
For every $k\ge1$,
\[
3T(k)\le B_2(k)=\bchoose{k+1}{2},
\]
and for every $k\ge3$,
\[
\bchoose{k-1}{2}\le3T(k).
\]
\end{lemma}

\begin{proof}
Recall $T(k)=\lfloor k^2/2\rfloor-\lceil k^2/3\rceil$ for $k\ge3$ and $T(1)=T(2)=0$;
the upper bound is trivial for $k=1,2$. For $k\ge3$,
\[
T(k)\le\frac{k^2}{2}-\frac{k^2}{3}=\frac{k^2}{6},
\qquad\text{so}\qquad
3T(k)\le\frac{k^2}{2}\le\frac{k(k+1)}{2}=B_2(k).
\]
For the lower bound, $\lfloor k^2/2\rfloor\ge(k^2-1)/2$ and
$\lceil k^2/3\rceil\le(k^2+2)/3$, so
\[
T(k)\ge\frac{k^2-1}{2}-\frac{k^2+2}{3}=\frac{k^2-7}{6},
\qquad
3T(k)\ge\frac{k^2-7}{2}.
\]
Since $(k^2-7)/2-(k-1)(k-2)/2=(3k-9)/2\ge0$ for $k\ge3$, this proves the lower
bound.
\end{proof}

\begin{proposition}[Excess bounds]\label{prop:excess}
For every $d\ge2$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
\item $3E_d(k)\le B_d(k)$ for every $k\ge1$;
\item $\bchoose{k+d-3}{d}\le3E_d(k)$ for every $k\ge3$.
\end{enumerate}
\end{proposition}

\begin{proof}
We use induction on $d$. For $d=2$ the assertions are Lemma~\ref{lem:base-bounds},
since $E_2=T$ and $B_2(k)=\binom{k+1}{2}$.

Assume the claims for $d\ge2$. For (i), using the recursion
$E_{d+1}(k)=\sum_{j=1}^{k}E_d(j)$ and the hockey stick Lemma~\ref{lem:hockey},
\[
3E_{d+1}(k)=\sum_{j=1}^{k}3E_d(j)\le\sum_{j=1}^{k}B_d(j)=B_{d+1}(k).
\]
For (ii), let $k\ge3$. Dropping the nonnegative terms $j=1,2$ and using the induction
hypothesis for $j\ge3$,
\[
3E_{d+1}(k)=\sum_{j=1}^{k}3E_d(j)
\ge\sum_{j=3}^{k}\bchoose{j+d-3}{d}
=\sum_{m=0}^{k-3}\bchoose{m+d}{d}
=\bchoose{k+d-2}{d+1},
\]
where the last equality is again the hockey-stick identity. Since
$(d+1)-3=d-2$, this is $\binom{k+(d+1)-3}{d+1}$, as required.
\end{proof}

\begin{corollary}\label{cor:ceil}
For $d\ge2$ and $k\ge3$,
\[
E_d(k)\ge\Bigl\lceil\frac{1}{3}\bchoose{k+d-3}{d}\Bigr\rceil\ge1.
\]
\end{corollary}

\begin{proof}
The first inequality is Proposition~\ref{prop:excess}(ii) and integrality of $E_d(k)$.
For the second, $\binom{k+d-3}{d}\ge1$ because $k+d-3\ge d$ when $k\ge3$.
\end{proof}

Proposition~\ref{prop:excess} is Theorem~\ref{thm:formal}(a,b).

\subsection{The asymptotic ratio}\label{sec:ratio}

\begin{proposition}[Asymptotic ratio]\label{prop:ratio}
For every fixed $d\ge2$,
\[
\lim_{k\to\infty}\frac{B_d(k)+E_d(k)}{B_d(k)}=\frac43 .
\]
\end{proposition}

\begin{proof}
For $k\ge3$,
\[
\frac{\binom{k+d-3}{d}}{\binom{k+d-1}{d}}
=\frac{(k-1)(k-2)}{(k+d-1)(k+d-2)}\longrightarrow1
\qquad(k\to\infty).
\]
By Proposition~\ref{prop:excess}, $\binom{k+d-3}{d}\le3E_d(k)\le B_d(k)$; dividing by
$B_d(k)>0$ and squeezing gives $E_d(k)/B_d(k)\to1/3$. Therefore
\[
\frac{B_d(k)+E_d(k)}{B_d(k)}=1+\frac{E_d(k)}{B_d(k)}\longrightarrow1+\frac13,
\]
which is $4/3$.
\end{proof}

This proves Theorem~\ref{thm:formal}(g).

\subsection{From sums of Gaussian terms to mixtures}\label{sec:tomixture}

\begin{lemma}[Term-to-mixture]\label{lem:to-mixture}
Let $k\ge1$, let $g_1,\dots,g_k\in\Gterm_d$, and let $N\in\N$. If the sum
$S=\sum_{i=1}^{k}g_i$ has at least $N$ nondegenerate modes, then there exists a
$k$-component Gaussian mixture $M\in\Gmix_{d,k}$ whose density has at least $N$
nondegenerate modes.
\end{lemma}

\begin{proof}
Write $g_i(x)=c_i\exp(-\frac12q_{P_i}(x-\mu_i))$ with $c_i>0$. Since $P_i$ is positive
definite, $\det P_i>0$. Put
\[
a_i=\frac{c_i(2\pi)^{d/2}}{\sqrt{\det P_i}}>0,\qquad A=\sum_{i=1}^{k}a_i>0,
\qquad w_i=\frac{a_i}{A}.
\]
Then $\sum_iw_i=1$, $w_i>0$, and
$a_i\phi_{\mu_i,P_i}=c_i\exp(-\frac12q_{P_i}(x-\mu_i))=g_i$. Hence
\[
S(x)=\sum_{i=1}^{k}a_i\phi_{\mu_i,P_i}(x)
=A\sum_{i=1}^{k}w_i\phi_{\mu_i,P_i}(x)=A\,M(x),
\]
where $M\in\Gmix_{d,k}$ is the mixture with means $\mu_i$, precisions $P_i$ and weights
$w_i$. By Lemma~\ref{lem:scaling} (positive scaling), $M$ has the same nondegenerate
modes as $S$, hence at least $N$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:formal}(f)]
Let $d\ge2$ and $k\ge3$. Apply Proposition~\ref{prop:universal} with $K=k$ to obtain
$g\colon\N\to\Gterm_d$ such that $\sum_{i<k}g_i$ has at least $B_d(k)+E_d(k)$
nondegenerate modes. By Corollary~\ref{cor:ceil},
$E_d(k)\ge\lceil\frac13\binom{k+d-3}{d}\rceil$, so $\sum_{i<k}g_i$ has at least
$B_d(k)+\lceil\frac13\binom{k+d-3}{d}\rceil$ nondegenerate modes (monotonicity of the
count in $N$). Lemma~\ref{lem:to-mixture} now produces a $k$-component Gaussian mixture
$M$ on $\R^d$ with at least that many nondegenerate modes. This is exactly the assertion
of Theorem~\ref{thm:formal}(f).
\end{proof}

The same argument, with $N=B_d(k)+E_d(k)$ instead of the rounded-down value, produces a
mixture with at least $B_d(k)+E_d(k)$ nondegenerate modes; this is the statement of
Corollary~\ref{cor:summary}(i). It is a prose corollary of
Theorem~\ref{thm:formal}(e) and Lemma~\ref{lem:to-mixture} and is not a separate
conjunct of the formal theorem.

\subsection{The numerical values}\label{sec:numbers}

Table~\ref{tab:numbers} lists the lower bound $B_d(k)+E_d(k)$ for
$d=2,\dots,6$ and $k=3,4,5,6,9,30$, together with the benchmark $B_d(k)$ and the ratio
at $k=30$. The entries are computed from the integer definitions by iterating the prefix
sum (equivalently, by \eqref{eq:Ed-convolution} together with $E_2=T$) and are exact. They
are not part of the formal statement of Theorem~\ref{thm:formal} and no analytic claim
relies on them.

\begin{table}[H]
\centering
\small
\caption{Exact integer lower bounds $B_d(k)+E_d(k)$ for the number of nondegenerate
modes, with the Sturmfels value $B_d(k)$ on the left of each arrow. The last column is
the ratio $(B_d(k)+E_d(k))/B_d(k)$ at $k=30$. Computed outside Lean from the definitions;
the first row at $k=9$ is the configuration of Figure~\ref{fig:geom}.}
\label{tab:numbers}
\vspace{4pt}
\begin{tabular}{@{}c rrrrrr c@{}}
\toprule
 & \multicolumn{6}{c}{components $k$} & ratio \\
\cmidrule(lr){2-7}
$d$ & $3$ & $4$ & $5$ & $6$ & $9$ & $30$ & at $k=30$ \\
\midrule
$2$ & $6\to7$ & $10\to12$ & $15\to18$ & $21\to27$ & $45\to58$ & $465\to615$ & $1.3226$ \\
$3$ & $10\to11$ & $20\to23$ & $35\to41$ & $56\to68$ & $165\to207$ & $4{,}960\to6{,}516$ & $1.3137$ \\
$4$ & $15\to16$ & $35\to39$ & $70\to80$ & $126\to148$ & $495\to607$ & $40{,}920\to53{,}430$ & $1.3057$ \\
$5$ & $21\to22$ & $56\to61$ & $126\to141$ & $252\to289$ & $1{,}287\to1{,}547$ & $278{,}256\to361{,}043$ & $1.2975$ \\
$6$ & $28\to29$ & $84\to90$ & $210\to231$ & $462\to520$ & $3{,}003\to3{,}547$ & $1{,}623{,}160\to2{,}092{,}594$ & $1.2892$ \\
\bottomrule
\end{tabular}
\end{table}

For example, at $d=2$ and $k=9$ the table gives $45\to58$: the forty modes of
Figure~\ref{fig:geom} (27 crossings and 13 triangles) plus the same-family pairs and the
nine centre modes. At $d=2,k=3$ the bound is $6\to7$, recovering the value $7$ of
\cite{KMO26}; at $d=3,k=3$ it gives $10\to11$, and in general for $d\ge2$ and $k=3$ the
bound is $\binom{d+2}{d}+1$.
\section{Formal verification}\label{sec:verify}

\subsection{The statement file and the solution}\label{sec:statements}

The formal counterpart of Theorem~\ref{thm:formal} consists of two pinned files. The
statement file \texttt{Challenge.lean} (94 lines) declares, in the namespace
\texttt{GmmUniversal}, the definitions of Section~\ref{sec:defs} and the seven theorem
signatures of Theorem~\ref{thm:formal}, with \texttt{sorry} bodies. The entry file
\texttt{src/Main.lean} (49 lines) imports the component libraries and proves five of the
seven theorems; the remaining two, \texttt{excess\_lower} and \texttt{excess\_upper},
are proved in \texttt{src/Lemmas/Arithmetic.lean} and are in scope in \texttt{Main.lean}
through the import. The comparator's export list contains all seven names. The two files
are pinned by
\begin{center}
\small
\begin{tabular}{@{}c@{}}
\toprule
\texttt{Challenge.lean}\\
\texttt{100b224e3ac06e06c1c5214935272c21c95af5f4a7d80f65e63c82fde0307f73}\\
\midrule
\texttt{src/Main.lean}\\
\texttt{6069e791032ca9f8cc7693693cc1c6201c9f2fc3f0415c90ea9d8ffc749402a1}\\
\bottomrule
\end{tabular}
\end{center}
The toolchain is \texttt{leanprover/lean4:v4.35.0}, with Mathlib at revision
\[
\texttt{56a005855ea17e0b0958f73ec801ae140b0a1679}.
\]
The option \texttt{autoImplicit} is
disabled throughout; the lakefile also sets \texttt{relaxedAutoImplicit} to
\texttt{false}, so no identifier is silently generalised.

\subsection{Replay through six kernels}\label{sec:replay}

The authoritative statement-fidelity and kernel check is the command
\begin{center}
\texttt{lake comparator --paranoid}
\end{center}
run in the project root. It rebuilds the pinned statement module and the solution module,
exports the seven theorem names together with their proof terms, and replays the terms
through six independent checkers. The run accepted the solution
(status \texttt{accepted}, mode \texttt{paranoid}) with the outcomes of
Table~\ref{tab:kernels}; the log ends with \texttt{Your solution is okay!} and the
process exit status is $0$.

\begin{table}[H]
\centering
\small
\caption{Kernels used by the paranoid comparator run. The last column is the acceptance
line reported in the comparator log.}
\label{tab:kernels}
\vspace{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
kernel & role & outcome \\
\midrule
\texttt{nanoda} (two passes) & independent external checker & accepts\\
\texttt{leanchecker-paranoid} & Lean's kernel in paranoid mode & accepts\\
\texttt{lean4lean} & independently implemented kernel & accepts, 37{,}523 declarations checked\\
\texttt{con-leche} & independent checker (\texttt{--verified}) & accepts 37{,}526 declarations\\
\texttt{con-ron} & independent checker (\texttt{--verified}) & accepts 37{,}526 declarations\\
\texttt{lean-default} & Lean's default kernel & accepts\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Axiom audit}\label{sec:axioms}

A separate audit was run on each of the seven exported theorems using
\texttt{\#print~axioms} in a file importing \texttt{Main}. Each of the seven names of
Theorem~\ref{thm:formal} was reported to depend on exactly
\begin{center}
\texttt{[propext, Classical.choice, Quot.sound]}.
\end{center}
These are the three axioms permitted by the comparator configuration
(\texttt{Classical.choice}, \texttt{Quot.sound}, \texttt{propext}); in particular
\texttt{sorryAx} does not occur, so no part of the seven theorems is assumed.

The solution tree under \texttt{src/} contains no \texttt{sorry} tokens, and no
\texttt{axiom}, \texttt{admit} or \texttt{native\_decide} declaration appears there. The
ridge-to-Gaussian passage is the theorem \texttt{gaussian\_transfer\_alt} of
\texttt{GaussianTransferAlt.lean}.

\subsection{The shape of the formal development}\label{sec:shape}

The solution under \texttt{src/} consists of 78 Lean files totalling 20{,}980 lines.
Table~\ref{tab:sources} gives the distribution by directory. Of these 78 files, 69
form the transitive import closure of \texttt{Main.lean} (68 modules under
\texttt{src/Lemmas} plus \texttt{Main.lean} itself; 19{,}461 lines), and 9 files
(1{,}519 lines) are not imported by \texttt{Main}.

\begin{table}[H]
\centering
\small
\caption{The formal source tree. Line counts include blank lines.}
\label{tab:sources}
\vspace{6pt}
\begin{tabular}{@{}lrrl@{}}
\toprule
directory & files & lines & contents \\
\midrule
\texttt{src/Lemmas/Planar} & 43 & 15{,}133 & planar core: frame, list, certificates, fan, transfer\\
\texttt{src/Lemmas/Pang} & 23 & 4{,}783 & \texttt{pang\_lift} and its analytic estimates\\
\texttt{src/Lemmas/Universal} & 3 & 277 & induction, Sturmfels consequence, term-to-mixture\\
\texttt{src/Lemmas/Analysis} & 1 & 221 & $C^2$ persistence of modes\\
\texttt{src/Lemmas} (top level) & 5 & 423 & definitions, arithmetic, asymptotic ratio\\
\texttt{src} (top level) & 3 & 143 & \texttt{Main.lean}, \texttt{Statements.lean}, \texttt{Scratch.lean}\\
\midrule
total & 78 & 20{,}980 & \\
\bottomrule
\end{tabular}
\end{table}

The formal proof follows the mathematical proof closely, with three organizational
features worth recording.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.0em,itemsep=2pt]
\item \emph{Definitions are literal}. \texttt{src/Lemmas/Defs.lean} (63 lines) fixes
\texttt{Vec}, \texttt{quadForm}, \texttt{PosDefMat}, \texttt{GaussianTerm},
\texttt{GaussianMixture}, \texttt{IsNondegMode} and \texttt{HasAtLeastModes} exactly as in
Section~\ref{sec:defs}. \texttt{src/Lemmas/Arithmetic.lean} (166 lines) proves the
arithmetic bounds \texttt{excess\_lower} and \texttt{excess\_upper};
\texttt{src/Lemmas/Asymptotic.lean} (174 lines) proves the $4/3$ limit.

\item \emph{The planar core is split into independent certificates.} The crossing
estimates are in the modules \texttt{CrossAux} to \texttt{CrossAux7} and
\texttt{CrossGeom}, \texttt{CrossMode}; the triangle estimates in \texttt{TriMode} and
\texttt{Tail}; the fan perturbation in \texttt{FanConv} and \texttt{FanMode}
(3{,}548 lines, closing \texttt{fan\_pair\_modes}); and the passage to Gaussian terms in
\texttt{GaussianTransferAlt} (350 lines, closing \texttt{gaussian\_transfer\_alt}). In that
module the parameter $\delta>0$ is not assumed to be good: the lemma
\texttt{exists\_good\_delta\_near} replaces it by a nearby $\delta'>0$ for which all fan
normals are pairwise nonparallel, the exceptional values being the roots of finitely many
explicit determinant polynomials. The module \texttt{Core} (139 lines) assembles these
into \texttt{planar\_core\_bound}.

\item \emph{The lifting and assembly layers are small.} The module \texttt{Lifting} (325
lines) proves \texttt{pang\_lift}, and the module \texttt{Induction} (99 lines) proves
\texttt{universal\_from\_components} by the hockey-stick induction. Finally,
\texttt{Sturmfels} (47 lines) proves \texttt{sturmfels\_from\_universal}, and
\texttt{ToMixture} (131 lines) proves \texttt{term\_sum\_to\_mixture}.
\end{enumerate}

\subsection{What is outside the formal statement}\label{sec:outside}

The seven statements of Theorem~\ref{thm:formal} are exactly the contents of the pinned
statement file. The following are not part of the formal statement:

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.0em,itemsep=1pt]
\item the number $m(d,k)$ and the assertion $m(d,k)>B_d(k)$: the formal statements are
existential statements about explicit Gaussian terms and mixtures, and
Corollary~\ref{cor:summary} is a prose consequence;
\item the decomposition of the mode count into crossings, triangle centres, same-family
pairs and centre modes, and the specific constants $L,D,b,\rho,\gamma$: these are proved
inside the formal development as internal lemmas, but they are not conjuncts of
\texttt{Challenge.lean};
\item the stronger mixture bound of Corollary~\ref{cor:summary}(i) with $E_d(k)$ rather
than $\lceil\frac13\binom{k+d-3}{d}\rceil$: it follows from
Theorem~\ref{thm:formal}(e) and Lemma~\ref{lem:to-mixture}, but the literal formal
mixture theorem is Theorem~\ref{thm:formal}(f);
\item the numerical table (Table~\ref{tab:numbers}) and the ratio column: computed
outside Lean from the integer definitions;
\item the literature comparisons, the scope discussion and the priority statement of
Section~\ref{sec:scope}: prose, with no formal content.
\end{enumerate}

\subsection{Provenance}\label{sec:provenance}

The research draft and the exact rational certificates of Section~\ref{sec:planar} were
prepared with OpenAI Codex; the Lean~4 formalization and the present manuscript were
produced in an AI-assisted proof-development workflow (Hermes agents). Every formal
claim reported in this section was re-checked against the raw artifacts: the file hashes
above, the comparator log, the axiom audit, and the source line counts. The author is
responsible for the content.
\section{Discussion}\label{sec:discussion}

\subsection{Open problems}\label{sec:open}

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.0em,itemsep=2pt]
\item \emph{The exact maximum.} The results of this paper are lower bounds. For fixed
$d\ge2$ and $k\to\infty$ we prove
\[
m(d,k)\ \ge\ B_d(k)+E_d(k)=\frac43B_d(k)(1+o(1)),
\]
while the known general upper bounds \cite{AEH,Ngu26} are vastly larger (exponential
in $k^2$ for fixed $d$). The exact value of $m(d,k)$ is open for every $d\ge2$ and
$k\ge3$, and it is not known whether the constant $4/3$ is asymptotically optimal.

\item \emph{The boundary cases.} In dimension $d=1$ the classical result $m(1,k)=k$
equals $B_1(k)=k$, so there is no excess; for $k=1$ and $k=2$ one has $B_d(1)=1$ and
$B_d(2)=d+1=m(d,2)$ by \cite{RayRen12}, and $T(1)=T(2)=0$ so our excess vanishes. Thus
$d\ge2$ and $k\ge3$ are exactly the regimes in which the construction produces new
modes, and the Sturmfels equality holds in the boundary cases.

\item \emph{One sequence for all prefixes.} Theorem~\ref{thm:formal}(c) and
Theorem~\ref{thm:formal}(e) provide, for each finite $K$, a sequence whose prefixes of
length at most $K$ all have the stated mode counts. The construction uses parameters
($\gamma=20K$, the fan size $\delta$) that depend on $K$. It is not asserted that a single
sequence $g\colon\N\to\Gterm_d$ works for every $k$ at once; whether such a sequence
exists is a natural structural question.

\item \emph{Other kernels and geometries.} The proof uses the exact one-dimensional
Gaussian profiles $g(s)=e^{-s^{2}/2}$ and the flat frame identity of Lemma~\ref{lem:frame}.
It does not address curved ambient spaces, other kernel families, or possible
higher-dimensional triple-concurrence mechanisms beyond the iterated lifting of
Section~\ref{sec:lifting}. No topological index or Euler characteristic appears anywhere
in the argument.
\end{enumerate}

\subsection{Relation to the planar paper and priority}\label{sec:priority}

The planar construction of \cite{DT26} arranges three families of $m$ ridges in a balanced
lattice with the same spacing $L=27/5$ and obtains
$\binom{3m+1}{2}+\lfloor 3m^{2}/2\rfloor$ modes for prefix size $3m$. The $k=9$ prefix of
the list used here has intervals $I_0=I_1=I_2=\{-1,0,1\}$ and is exactly the $m=3$
configuration of \cite{DT26} (Figure~\ref{fig:geom}). The new ingredients here are the
alternating left/right extension rule, which makes a single ordering work for every
prefix length $k$ with balanced family sizes, and the composition with Pang's lifting
lemma to obtain every dimension $d\ge2$. The counterexample at $(d,k)=(2,3)$ was already
obtained by Kabata, Matsumoto and Okuno \cite{KMO26}; the binomial lower bound in every
dimension is Pang's Theorem~1.2 \cite{Pang26}. No claim of priority is made for any of
these ingredients or for the present combination.

\subsection{Provenance and disclosure}\label{sec:disclosure}

The provenance of the research draft, the formalization and the verification of all
formal claims is recorded in Section~\ref{sec:provenance}.

\appendix

\section{The seven formal statements}\label{app:lean}

The following is the block of the pinned file \texttt{Challenge.lean} (lines 63--92)
containing the seven theorem signatures. Lean's Unicode notation is typeset in standard
math symbols; identifiers are unchanged and line breaks follow the source, with one
additional break in the last signature to fit the margin.

\medskip
\begin{flushleft}\small\ttfamily
theorem excess\_lower (d k : $\mathbb{N}$) (hd : 2 $\le$ d) (hk : 3 $\le$ k) :\\
\hspace*{2.2em} (k + d - 3).choose d $\le$ 3 * excess d k := by sorry\\[3pt]
theorem excess\_upper (d k : $\mathbb{N}$) (hd : 2 $\le$ d) (hk : 1 $\le$ k) :\\
\hspace*{2.2em} 3 * excess d k $\le$ binomB d k := by sorry\\[3pt]
theorem planar\_simultaneous\_prefix\_bound (K : $\mathbb{N}$) :\\
\hspace*{2.2em} $\exists$ g : $\mathbb{N}$ $\to$ GaussianTerm 2, $\forall$ k, 1 $\le$ k $\to$ k $\le$ K $\to$\\
\hspace*{3.2em} HasAtLeastModes (fun x $\Rightarrow$ $\sum$ i $\in$ Finset.range k, (g i).eval x)\\
\hspace*{4.2em} (binomB 2 k + excess 2 k) := by sorry\\[3pt]
theorem pang\_dimension\_lifting (s K : $\mathbb{N}$) (g : $\mathbb{N}$ $\to$ GaussianTerm s) (N : $\mathbb{N}$ $\to$ $\mathbb{N}$)\\
\hspace*{2.2em} (h : $\forall$ k, 1 $\le$ k $\to$ k $\le$ K $\to$\\
\hspace*{3.2em} HasAtLeastModes (fun x $\Rightarrow$ $\sum$ i $\in$ Finset.range k, (g i).eval x) (N k)) :\\
\hspace*{2.2em} $\exists$ G : $\mathbb{N}$ $\to$ GaussianTerm (s + 1), $\forall$ k, 1 $\le$ k $\to$ k $\le$ K $\to$\\
\hspace*{3.2em} HasAtLeastModes (fun x $\Rightarrow$ $\sum$ i $\in$ Finset.range k, (G i).eval x)\\
\hspace*{4.2em} ($\sum$ j $\in$ Finset.Icc 1 k, N j) := by sorry\\[3pt]
theorem universal\_lower\_bound (d : $\mathbb{N}$) (hd : 2 $\le$ d) (K : $\mathbb{N}$) :\\
\hspace*{2.2em} $\exists$ g : $\mathbb{N}$ $\to$ GaussianTerm d, $\forall$ k, 1 $\le$ k $\to$ k $\le$ K $\to$\\
\hspace*{3.2em} HasAtLeastModes (fun x $\Rightarrow$ $\sum$ i $\in$ Finset.range k, (g i).eval x)\\
\hspace*{4.2em} (binomB d k + excess d k) := by sorry\\[3pt]
theorem sturmfels\_conjecture\_fails (d k : $\mathbb{N}$) (hd : 2 $\le$ d) (hk : 3 $\le$ k) :\\
\hspace*{2.2em} $\exists$ M : GaussianMixture d k,\\
\hspace*{3.2em} HasAtLeastModes M.eval (binomB d k + ceilDiv3 ((k + d - 3).choose d)) := by sorry\\[3pt]
theorem lower\_bound\_asymptotic\_ratio (d : $\mathbb{N}$) (hd : 2 $\le$ d) :\\
\hspace*{2.2em} Filter.Tendsto\\
\hspace*{3.2em} (fun k : $\mathbb{N}$ $\Rightarrow$ ((binomB d k + excess d k : $\mathbb{N}$) : $\mathbb{R}$) / (binomB d k : $\mathbb{R}$))\\
\hspace*{3.2em} Filter.atTop (nhds (4 / 3)) := by sorry
\end{flushleft}

\medskip

\noindent The surrounding definitions (lines 11--61 of \texttt{Challenge.lean}) fix
\texttt{Vec d}, \texttt{quadForm}, \texttt{PosDefMat}, \texttt{gaussianDensity},
\texttt{GaussianTerm}, \texttt{GaussianMixture}, \texttt{IsNondegMode},
\texttt{HasAtLeastModes}, \texttt{binomB}, \texttt{triangles}, \texttt{excessAux},
\texttt{excess} and \texttt{ceilDiv3}; they are transcribed in
Definitions~\ref{def:term}, \ref{def:mixture}, \ref{def:modes}, \ref{def:counting} and
Remark~\ref{rem:lean-defs}. The file
hash is recorded in Section~\ref{sec:verify}.

{\raggedright

}

\end{document}